\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Exact geodesic records and entropy in planar first-passage percolation},
  pdfauthor={Mark Gladden - Astra 6.3}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\K}{\mathcal K}
\newcommand{\Pp}{\textup{P}}
\newcommand{\slack}{\mathcal A}

\DeclareMathOperator{\supp}{supp}
\title{Exact geodesic records and entropy in planar first-passage percolation}
\author{Mark Gladden - Astra 6.3\\[.4ex]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We assume specific original-law estimates in Fluctuations and curvature in
planar first-passage percolation, Hexagon 2612.02098v1. Under these inputs,
for useful edge-time laws with a finite exponential moment, the joint
empirical records of exact simple geodesics in a direction converge as sets
to a deterministic compact convex body. The records retain the translated
marked environment and the ordered steps. Allowing sublinear excess time
gives the same body, including when there are ties at zero. For each
target in the body, the upper and lower exponential rates of exact path
counts agree when endpoint distance goes to infinity at fixed neighborhood
size and the neighborhoods then shrink to the target. The rate is the
conditional step entropy given the entire rooted field times the number
of steps per unit displacement. The formula includes nonergodic records.
Every bounded local tilt selects a unique record. We classify
uniqueness of several edge-time statistics and realize all minimizing label
measures in Bates's variational formula. We also obtain dimensions of
ray families with prescribed compact connected sets of empirical limits
and identify the invariant probability body as a simplex.
\end{abstract}

\section{Introduction and statement}
An all-zero square can provide a choice between one step and three at
identical passage time. For a useful law on $\{0,1\}$ with a zero atom,
the number of unit-time edges of any geodesic equals its passage time,
while the number of zero edges can vary. Positive times can also give
choices visible to some statistics. For example, among the three positive values
$1,\sqrt{2},2\sqrt{2}-1$, two copies of the middle value sum to the
other two. Every integer relation between the three has coefficient sum
zero. With a useful law supported on these values, the total number of steps
has the same limit along all choices of geodesic in a given direction,
while the frequency of the middle value can have different limits.
The distinction persists for joint observations of the turns of the path
and of the edges it leaves unused.

Our question is whether a limiting record obtainable at a vanishing
relative excess in time can be obtained at \emph{exactly} minimum time
along the prescribed endpoints. There is a second question about the
number of exact paths giving each such record. The proof of the first
answer uses an estimate for the best local score among all primary
minimizers of a strip problem. Section~\ref{sec:strip} proves this estimate by
inserting a low-score interval into one of many possible locations of a
high-score crossing. The output allows only a small number of locations
and heights to be decoded. This constrains the probability of low scores.
The estimate supplies interchangeable exact choices on a common reference
path. Rounding their mixtures gives realization by individual simple paths.
For the second answer, a fixed-length replacement class retains the
letters of the initial and terminal zero runs. This preserves simplicity
and provides the count within an arbitrary neighborhood. Mandatory vertices
are used separately to control the sensitivity of the weighted count.

Let $E$ be the unoriented nearest-neighbor edges of $\ZZ^2$. At each edge
put an independent copy of $(U,X)$, with $U$ uniform on $[0,1]$ and
$X=\tau(U)$ for a fixed nonnegative Borel map $\tau$. Write $\nu$ for the law of $X$.
The arguments for the records also allow iid pairs with an auxiliary
standard Borel mark, represented as a Borel subset of a compact metric
space. Results specifically about Bates's labels use the uniform
representation. The assumption on $\nu$ is
\begin{equation}\label{eq:useful}
 \EE e^{bX}<\infty\quad(\text{some }b>0),\qquad
 \begin{cases}
 \nu\{0\}<1/2,&\inf\supp\nu=0,\\
 \nu\{\inf\supp\nu\}<\vec p_c,&\inf\supp\nu>0 ,
 \end{cases}
\end{equation}
where $\vec p_c$ is the critical probability for oriented bond percolation.
A path is vertex-simple. Walks are used in comparisons. Denote the cost
by $T(P)$ and the unrestricted minimum between vertices by $T_*(x,y)$.

Put $n=|y-x|$ with Euclidean norm, and let $v_i$ be the successive vertices
of a path $P$ of length $M$ from $x$ to $y$. At step $i$ record the whole
field translated by $v_i$ and the word indexed relative to that step,
padded with a symbol outside its original range. Thus the record space $Y$
is a compact product, using $[0,\infty]$ for the time coordinates and a
finite alphabet for steps and padding. Write $\Gamma_P=n^{-1}\sum_{i<M}
\delta_{r_i}$ for the finite empirical measure, and $S_f(P)$ for the sum
of a test $f$ over these records. A local test uses finitely many field
coordinates and a finite past and future of the word. The probability law
at a traversal associated to $\lambda\in\K_v$ is
$\bar\lambda=\lambda/a(\lambda)$, where $a(\lambda)=\lambda(1)$.

For a probability law $\eta$ invariant under advance along the path, let
$D^L$ be the word of its next $L$ steps and $\omega$ the whole marked field
at the root. Define
\[
 D(\lambda)=\inf_{L\ge1}L^{-1}H_{\bar\lambda}(D^L\mid\omega),
 \qquad h(\lambda)=a(\lambda)D(\lambda).
\]
Entropy uses natural logarithms. The time constant is denoted by $\mu$.
The family $\slack_{xy}(b)$ consists of paths of cost at most
$T_*(x,y)+b$.

\begin{theorem}[Exact realization, counts and selection]\label{thm:main}
Assume \eqref{eq:useful} and the estimates specified in
Section~\ref{sec:inputs} from \emph{Fluctuations and curvature in planar
first-passage percolation}, Hexagon 2612.02098v1. Then there is a
deterministic Hausdorff-continuous family of nonempty compact convex sets
$\K_v$ of finite measures for unit directions $v$. The laws $\bar\lambda$
are invariant under advance and supported on two-sided simple paths
optimal on every finite subinterval.
\begin{enumerate}
\item Almost surely, along every sequence with $n\to\infty$,
$(y-x)/n\to v$ and $b=o(n)$, $b\ge0$, the actual empirical sets for
$\slack_{xy}(0)$ and $\slack_{xy}(b)$ converge in Hausdorff distance to
$\K_v$. This holds simultaneously for starts $|x|\le n^k$ for each fixed
$k<\infty$. Any prescribed countable list of bounded local Borel
coordinates may be adjoined to the weak topology for this conclusion.
\item For each $\lambda\in\K_v$, the upper and lower exponential rates
of the counts in neighborhoods of $\lambda$, as the neighborhoods
decrease to it after $n\to\infty$, both equal $h(\lambda)$. This holds
for each of the two path families, with the same endpoint quantifiers.
For each bounded local Borel potential $g$ the limiting normalized log
partition function is
\begin{equation}\label{eq:pressure}
 p_v(g)=\max_{\lambda\in\K_v}\bigl(h(\lambda)+\lambda(g)\bigr).
\end{equation}
The quenched rate function under weights $e^{S_g}$ is
$p_v(g)-h(\lambda)-\lambda(g)$ on $\K_v$ and $+\infty$ elsewhere.
\item The maximizer in \eqref{eq:pressure} is unique. The pressure has
locally H\"older continuous first derivatives in any finite list of bounded
local test parameters. On compact parameter balls it is strongly convex
along the linear span of differences of attainable joint means.
\end{enumerate}
The exceptional event may depend on the prescribed Borel tests and
potentials. A common event suffices for a prescribed finite list of
tilt tests and all their real coefficients. Counts in part 2 use
neighborhoods of fixed radius in the inner limit.
\end{theorem}

Bates~\cite[Theorem 2.1 and Remark 2.4]{Bates} gives the label variational
problem and asks about the converse realization of its minimizers.
Krishnan, Rassoul-Agha and Sepp\"al\"ainen~\cite[Theorem 2.3,
Remark 2.4 and Section 3.1]{KRS} relate length to derivatives in a uniform weight shift
and discuss the attainable lengths of exact paths. Jacquet's
pattern theorem~\cite[Theorem 1.4]{Jacquet} supplies the extensive
occurrence of the finite exchanges used below. Damron, Hanson, Janjigian,
Lam and Shen~\cite[Theorems 1.1--1.2]{DamronET} give bounds for edge-time
frequencies. Nakajima~\cite[Theorems 1--2]{Nakajima} gives almost-sure
exponential-scale bounds for the exact undirected count along a coordinate
axis, with an atom required for the lower bound and a second moment
for the upper bound. Zhang~\cite[Eq.~(1.10)]{Zhang} asks about convergence
of the planar log count per unit distance below the zero-percolation
threshold. Directional counts organized by empirical data also occur in
directed last-passage percolation~\cite[Theorems A--B]{Gatea}. For related
quenched variational methods in step-indexed random walk ensembles see
Rassoul-Agha and Sepp\"al\"ainen~\cite[Theorem 2.2]{RS}. Here the count is
constrained by exact undirected optimality, simplicity and the entire
rooted record. Its entropy conditions on the field under the record law.

\section{Planar inputs and elementary comparisons}\label{sec:inputs}
We use the following statements of \cite{P}, denoted by \Pp, as
hypotheses at the original law. All the results below are conditional
on these statements. In particular, the movable-endpoint argument
uses the fractional covers and conditional middle-slab estimates,
in addition to shape and fluctuation bounds. For a different
planar coalescence result under absolute continuity, an exponential
moment and more than $32$ extreme points of the limit shape, see
Dembin, Elboim and Peled~\cite[Theorem 1.1]{DembinET}. We recall the
forms used below, including the conditioning in the separation estimates.

In a lattice symmetry chart let $q\in[-1,1]$ be the reference slope,
$p(z)=z_2-qz_1$, $g_0(q)=\mu(1,q)$, and
$\ell(z)=g_0(q)z_1+g_0'(q)p(z)$. Put $A(P)=T(P)-\ell(\Delta P)$.
The strips between two integer columns omit vertical edges on both
faces, as in \Pp, Section~2.3.
Use the scales $Q_s,W_s$ of \Pp. By (23.16)--(23.17), $g_0''$ is bounded
above and away from zero uniformly in the charts and
$Q_s\asymp s^{1/3}$, $W_s\asymp s^{2/3}$. Constants below absorb
comparisons of these scales. For $x\ne y$, $t\ge1$, $r\ge1$,
and a prescribed simple path $P_0$ with $u\ge0$, the bounds
(1.2), (2.1) and (2.2) of \Pp{} read, in order,
\begin{align*}
 \PP\bigl(|T_*(x,y)-\mu(y-x)|>Ct^2 |y-x|^{1/3}\bigr)&\le e^{-t},\\
 \PP\bigl(\exists P\text{ from }x,\ |P|\ge r,\ T(P)\le cr\bigr)
      &\le Ce^{-cr},\\
 \PP\bigl(T(P_0)>C|P_0|+u\bigr)&\le Ce^{-c(|P_0|+u)} .
\end{align*}
The disjoint occurrence inequality for decreasing cost
witnesses on disjoint edges is the version of \Pp, Section~2.2, including
weak inequalities at atoms. Its functional form appears in (20.3).
\begin{itemize}
\item By Proposition 18.4, (18.9), from a cell of dimensions $s,W_s$
(or to it, with the same forward displacement), every walk has
\[
 A\ge c|p(\Delta)|/Q_s+c(\Delta_1)_-Q_s/s
       -C\bigl(t+(\Delta_1)_+/s\bigr)Q_s
\]
off probability $Ce^{-ct}$, $t\ge1$.
\item Lemmas 19.1--19.2 and (19.9) give, for compact endpoints on opposite
faces, tight upper reduced costs in units $Q_s$ for both plane and strip.
At comparable forward separations $d$ the lower bound for plane cost is
$(1-\epsilon)K(d,z)-E$ and the upper bound for the intervening strip is
$(1+\epsilon)K(d,z)+E$, in reduced units, where
\[
 K(d,z)=\mu(d,qd+z)-\ell(d,qd+z).
\]
Here $E/Q_d$ is bounded by a power, depending on $\epsilon$, of a
stretched exponentially bounded random variable plus the logarithm of
the scaled endpoint offsets. These bounds are simultaneous in the
time window of Lemma 19.2. The upper bound requires $|z|\le u_*d$.
\item Lemma 21.2 controls every visit between the specified
columns by $CHW_s$ and every reduced subcost between such visits by
$CHQ_s$, for endpoints of offset $\le HW_s$ and reduced cost $\le HQ_s$,
off $Ce^{-cH}$. This applies to walks. We also use its common control
event with $M=\lceil H^{40}\rceil$ in Lemma 21.5.
Lemma 21.3 supplies a positive-probability fast crossing with reduced
cost at most $-cQ_s$ within a tube of fixed scaled width. The lemma
allows lengths in $[s/2,3s]$ and includes rounded anchors on the
reference line among its endpoint pairs.
\item Theorem 21.1 in the strip or plane, with one deterministic pair
priced finitely, gives contact in any fixed interior longitudinal band
of all paths within $\varepsilon Q_s$ of its optimum, off
$C(\varepsilon+s^{-1})^c$ for that band.
Corollary 20.4 gives all moments of the fractional vertex cover
mass for crossings with initial height interval $HW_s$ and reduced
cost bound $HQ_s$, with $d$th moment bounded by $C_d(1+H)^{3d}$
uniformly over finite subgraphs.
\item Lemma 21.5 works in the plane or strip with endpoints in the
first and last quarters and pair prices measurable outside the
middle half, with a finite attained minimum. For any fixed closed
interval of positive length inside that half and
$d_1>0$, at parameter $J$ and scale $s\ge J^{L_0}$, paths with slack at
most $J^{-L_0}Q_s$ satisfying (21.4) at budget $J$ have joint column
diameter at most $W_s/J$. Failure intersected with the common
control event has conditional probability $\le J^{-d_1}$ given
the exterior. The constant $L_0$ can depend on $d_1$ and the interval.
Proposition 21.8 excludes edge-disjoint strip crossings with endpoint
offsets $\le m^\gamma W_s$, costs $\le m^\gamma Q_s$ and joint column
diameter $\le m^{-2}W_s$, off $Ce^{-cm^c}$ for $s\ge Cm^2$.
\end{itemize}
Local tests using an extension to the plane will always be defined
by the asserted property in the specified graph. Disjoint strips
then provide independent tests.

We record some consequences used repeatedly. In any polynomial
box at scale $s$, outside $O_D(s^{-D})$,
\begin{equation}\label{eq:loglength}
 T(P)\ge c|P|-C_D\log(2s)
\end{equation}
for all simple paths with a start or end there. Indeed sum (2.1)
over lengths exceeding a sufficiently large logarithm and over the
box. For a prescribed vertex the logarithmic term can be replaced
by $Ct$ with exception $Ce^{-ct}$. A small convex combination of
this last bound, after subtracting $\ell$, and (18.9) at unit scale
absorbs the transverse linear term. It gives, with the same type
of tail at either end,
\begin{equation}\label{eq:lenred}
 A(P)\ge c_1|P|-C_1(\Delta_1)_+-C_1t .
\end{equation}
For compact endpoints and tight reduced costs at scale $s$, Lemma 21.2
and a union over sites give, for every ordered subpath between visits
in the specified columns,
\begin{equation}\label{eq:order}
 |P[i,j)|\le C(x_j-x_i)_+ +O_{\PP}(Q_s+\log s),
\end{equation}
where $x_i$ is the column of the $i$th vertex. The implicit random
bound is uniform over the candidates. With a fixed budget $H$ the
bound holds with error $CHQ_s+C_D\log s$ on the corresponding
control events. In particular fixed fractional drawdowns are absent
with probability tending to one. This also follows for optimizers
with compact endpoints by (19.9). In a strip, the count of origins
whose test windows require missing edges is $o_{\PP}(s)$ by
\eqref{eq:order} from the start through the last visit to the left
margin, and from the first visit to the right margin to the end.
An \emph{internal} score sets these terms to zero. Bounds for full
scores become strip tests by using the internal scores and testing
the count of affected terms.

For any fixed finite list of local tests, separately padding pieces at
a join costs at most a fixed constant per join in the sums. A piece
is always an interval in path order, even when it makes excursions.
For loop erasure take the last occurrence of the current vertex
in the remaining original walk, skip to it, keep the next edge if
there is one, and iterate. Deleted intervals are disjoint original
closed walks. In a concatenation of simple pieces each nonempty
interval has a join in its interior. At exact cost each deleted
edge has weight zero. At slack $b$ the deleted cost is at most $b$.

For a scalar test select a whole-score maximizer among the simple
primary minimizers in each problem, with residual ties resolved by
length and then a fixed order of step words. The lists are finite
by (2.1) and a finite competitor, and all rules are measurable.
Suppose an alternative between two ordered visits of a selected
path is admissible in its graph and has equal primary cost. Splice it
in, erase, and compare with the original selection. At most two
original deleted intervals straddle joins. In a polynomial box on
\eqref{eq:loglength} each of their intersections with a simple piece
has length $O(\log s)$, because it is zero. With separate padding,
\begin{equation}\label{eq:recipient}
 S_f(\text{recipient interval})\ge S_f(\text{alternative})-O_f(1+\log s).
\end{equation}
Both scores are separately padded and evaluated in the recipient's
field. The spliced walk has the same time as the selected path, so
erasure yields an exact competitor. Its full score is at least the
original exterior score plus the alternative score minus the loss
just bounded. The original full score is at least this much by selection.
Here the exterior cancels up to lost steps and changed word windows.
To read the alternative's score in a different field, its spatial
windows must be unchanged. If two intervals meet at both ends,
are primary optimal in their graphs and are mutually admissible,
two substitutions give the primary equality required for
\eqref{eq:recipient}. On an isolated zero
square $ABCD$, a longest optimizer from $A$ to $D$ takes $ABCD$.
Its $BC$ piece is shorter than the simple optimizer $BADC$ between
the middle vertices. The comparison with an alternative is made
against a whole selected path.

\section{Exact strip preferences}\label{sec:strip}
Fix a chart, a scalar local test $|f|\le1$ and its padding convention.
Throughout this section scores are per horizontal unit.
Let $z_s=(s,\operatorname{round}(qs))$ and define
\begin{align*}
 E_s(\rho,t)&=\{\exists P:0\to z_s,\ A(P)\le\rho s,\ S_f(P)>ts\},\\
 u&=\sup\big\{t\in\R:\ \text{for every }\rho>0,
                      \ \limsup_{s\to\infty}\PP(E_s(\rho,t))>0\big\}.
\end{align*}
Rounding here and in the strip constructions affects only bounded
numbers of columns or units of height. Shape, \eqref{eq:loglength}
and existence of minimizers give $|u|<\infty$. The property defining
the supremum holds below $u$. Above $u$ the probability tends to zero
for some positive $\rho$.

\begin{proposition}[Uniform exact strip preference]\label{prop:strip}
Fix $H,\epsilon>0$. With probability tending to one as $s\to\infty$,
for every pair on opposite strip faces of length $s$ with offsets
at most $HW_s$, the full score of its selected primary optimizer
is at least $(u-\epsilon)s$. For the same endpoint window, every
simple crossing with $A\le HQ_s$ has score at most $(u+\epsilon)s$
with probability tending to one.
\end{proposition}

\subsection{Upper bounds and the count of strip words}
For any two deterministic columns separated by $l\asymp s$,
compact-offset simple paths with tight reduced cost in $Q_s$ units
have score at most $ul+o_{\PP}(s)$, in the uniform upper-error sense.
Join their endpoints by vertical connections to a translated reference
pair at the actual separation $l$. Uniformly over the compact windows,
the lengths and costs of these connections are $o_{\PP}(s)$ by (2.2).
Their tangent corrections are of the same order. Shape bounds the
cost removed from the composed walk by $o_{\PP}(s)$. At most two
deleted intervals cut the original middle piece. By
\eqref{eq:loglength} their loss of length in this piece is
$o_{\PP}(s)$. Thus a violation would give, at some positive score
tolerance, reference paths with every fixed positive linear
allowance and positive limiting upper probability, contrary to
the definition of $u$. Tight cutoffs can first be bounded with
arbitrarily high probability. This proves the upper half of the
proposition.

For controlled optimizers in such macroscopic strips the same argument
gives, uniformly over \emph{all} their ordered subintervals,
\begin{equation}\label{eq:upperinterval}
 S_f(P[i,j))\le u(x_j-x_i)+o_{\PP}(s).
\end{equation}
Indeed take an internal deterministic mesh of spacing at most $\delta s$.
For short increments use \eqref{eq:order}, which also excludes
negative increments of order $s$. For longer increments take two
mesh columns just inside the visits and their ordered first hits
within the piece. The uncovered length is at most $C\delta s+o_{\PP}(s)$.
Use the column-pair bound jointly on the finite mesh, then send
$\delta$ down. In particular a lower bound $u(x_j-x_i)-e$ on a
parent interval gives the same lower bound on any child with
additional error at most twice the error of \eqref{eq:upperinterval}
plus a padding constant. The error is additive at the parent scale.

Here is a uniform estimate for the short strip pieces of a long path.
Fix $r$ sufficiently large, total horizontal displacement $l=mr+b$,
$0\le b<r$, and use strips of width $r$. One can also use
deterministic widths in $[r,2r]$ with one end remainder of width
at most $2r$. From each interval of successive first hits of faces
retain the segment from the last left visit before the right hit
to that hit. It is a crossing in the face-omitted strip. Omitted
initial pieces have horizontal increment zero. Include the entire
tail after the last first hit even when $b=0$. Let $h_j$ be the bins
of width $W_r$ at the first hits, measured in offset from the
reference line, $V=\sum_{j=1}^m |h_j-h_{j-1}|$, and $D_0$ the
omitted length. Write $A_j$ and $p_j$ for the reduced costs and
offset increments of retained pieces. For $B\ge1$, assume the
total reduced cost is at most $mBQ_r$ and the remaining horizontal
displacement $b$ is at most $mBQ_r$. Off probability $Ce^{-cm}$,
all such paths from the specified start satisfy
\begin{equation}\label{eq:stripcount}
\begin{aligned}
 V&\le CmB, & D_0&\le CmBQ_r,\\
 \sum_j |p_j|&\le CmBW_r, & \sum_j(A_j)_+&\le CmBQ_r,\\
 \sum_{j\in F}|P_j|&\le C|F|r+CmBQ_r .
\end{aligned}
\end{equation}
The last bound holds for every $F\subset\{1,\ldots,m\}$.
Constants are uniform in the slope chart. To prove this, (18.9) in a
terminal cell of each retained strip gives a strip-measurable
allowance $Z_{j,h_j}$ with uniform exponential tail and
$A_j\ge c|p_j|/Q_r-C(1+Z_{j,h_j})Q_r$.
The $Z$'s for a specified list are independent. Bin rounding and
the bound on offset variation per omitted step give
$V\le m+(\sum_j|p_j|+C D_0)/W_r$. For each piece use the charge
$B(P)=(c_1|P|-C_1(\Delta_1)_+-A(P))_+$.
By \eqref{eq:lenred}, for paths with a specified start bin
(omitted piece) or terminal bin (retained piece), the supremum of
$e^{\lambda B(P)}$ has expectation at most $C(1+W_r)$ for
small fixed $\lambda>0$. The terminal remainder uses its start bin.
For a fixed list, use (20.3) on the deterministic families of
pieces with these constraints. The charge exponentials are
nonincreasing in each candidate's cost. The pieces of a simple
path are edge-disjoint even when an omitted piece visits another
strip. The expected supremum of the product is at most
$[C(1+W_r)]^{2m+1}$. An empty piece has charge zero.

There are at most $2^m\binom{v+m}{m}$ lists of variation $v$
from a fixed initial bin. Exponential Markov and the power series
$\sum_{v\ge0}\binom{v+m}{m}a^v=(1-a)^{-m-1}$ give simultaneously
$\sum Z\le C_\theta m+\theta V$ and total charges
$\le C(m+1)\log(2r)+V$, off $Ce^{-cm}$. Summing the strip
lower bounds on the retained pieces and the length lower bounds
on the omissions gives
\[
 \frac{\sum_j|p_j|}{W_r}+\frac{D_0}{Q_r}
 \le C\left(mB+\sum_j Z_{j,h_j}+\frac{b+\sum B(P)}{Q_r}\right).
\]
Use $W_r\asymp Q_r^2$, the two charge sums and $b\le mBQ_r$.
Taking $\theta$ small and then $r$ large makes the coefficient
of $V$ on the right small enough to absorb by the bound for $V$.
This gives the first three bounds. The negative parts of the
retained costs are bounded by the $Z$ estimate and the omitted
cost from below by the length charge. The total cost then bounds
positive parts. The same length charges on a subset give the last
bound. Fixed-factor scale changes for widths in $[r,2r]$ only
change constants in these inequalities.

For $B=1$ there are at most $e^{C_0m}$ relevant bin lists on
\eqref{eq:stripcount}. If a strip-only test at each deterministic
terminal bin fails with probability at most $p_\theta$, then off
$Ce^{-cm}$ at most $\theta m$ strips fail on \emph{every} relevant
list. Choose $2e^{C_0}p_\theta^{\theta}<1$, and sum the product
probabilities over lists and failed positions. A deterministic integer
translate of the reference line through a bin suffices for tests
using compact endpoints. The start window for a retained crossing is controlled by its
actual offset increment $p_j$. The bound on $\sum |p_j|$ in
\eqref{eq:stripcount} puts both ends within a compact window
about the terminal bin line except in a specified small fraction.

\subsection{A high-score probability independent of accuracy}
There are $H_0,p_0>0$ such that for every $\delta>0$ and all large
$r$ the probability of an own-strip primary optimizer with
endpoints in the $H_0W_r$ window and score above $(u-\delta)r$ is
at least $p_0$. It suffices to prove this for $0<\delta<1$.
Choose $H_0$ using \eqref{eq:stripcount}, with rounding room, so
that at most $m/8$ endpoint pairs miss the slightly smaller
window used to allow an integer intercept in each bin.
Take $p_0<p_{1/4}/2$. If the assertion fails for arbitrarily
large $r$, the internal event of an optimizer above
$(u-3\delta/4)r$ in the smaller window has probability below
$p_{1/4}$ at those $r$. Indeed, on the simultaneous face-count
bound with loss at most $\delta r/4$, it implies the full
high-score event in the $H_0W_r$ window after translation.
Use the strip-list bound on this internal event and a separate
small-failure test for the face count. Outside those exceptions,
the small-window primary optimizers have full score at most
$(u-\delta/2)r$.

Choose now a small fraction $\theta$ depending on $\delta$,
and a larger endpoint window losing at most $\theta m$ pairs.
In it, the upper bound in Proposition~\ref{prop:strip} and
(19.9) make the test of scores above $(u+\delta/16)r$ for
optimizers as rare as required, with a smaller tolerance
internally and a separate face-count test. Fix one violating $r$
large enough for these estimates and for $Q_r/r$ and the
seam cost per unit length to be small. At this fixed $r$ the
minimum gap to a \emph{strictly larger} simple crossing cost
over the finite endpoint window is positive almost surely
(use infinity for an empty set of higher costs). Indeed the
paths within one unit of the optimum form a finite list by
(2.1). Choose a deterministic $\kappa_r>0$ so a gap below it
is a strip test of failure probability $\le p_\theta$.

On a long path to the reference endpoints, the sum of the local
excesses above own-strip optima is at most the global excess
because simultaneous substitution gives a competing walk.
Choose $\rho>0$ so $\rho l\le mQ_r$ eventually and
$\rho<\theta\kappa_r/(4r)$. By shape, on $A\le\rho l$ only
$\theta m$ retained pieces can have excess $\ge\kappa_r$
with probability tending to one. This puts every piece in the
large window, outside the indicated exceptions, at its
exact strip optimum. At least half the pieces have the improved
bound and all but $O(\theta m)$ have the upper bound. The score
and horizontal contribution of exceptions and omissions cost
$O_f(\theta+Q_r/r+1/r)$ per horizontal unit by
\eqref{eq:stripcount}. These choices give a total score at
most $(u-\delta/10)l$ with probability tending to one,
uniformly on $A\le\rho l$. The definition below $u$ gives a
contradiction. All primary ties are included in the tests.

\subsection{Movable ends and two meetings}\label{sec:meet}
We give the comparison used both to transport high scores and to
insert a low interval. In a strip of length $s$, let $\alpha$
be any compact-endpoint primary crossing. At its thirds take
ordered visits $x,y$. Let $\beta$ be an optimizer between
$x',y'$ within $\xi s$ longitudinally and $\xi W_s$ in offset
of $x,y$, respectively. It may minimize in the strip of its
faces, or in the outer strip and stay there. More generally an
intermediate graph is allowed if it contains the strip of its
faces and lies in the outer strip. Take two fixed interior
buffers strictly between the thirds, one on each side of the
region to be compared. With failure as small as desired, for
$\xi$ small and then $s$ large, all these pairs have ordered
meetings in the two buffers. The pieces between the meetings
are strictly inside the two inner pairs of faces and admissible
in both graphs used in the applications.

Here and in this comparison use fixed compact controls on offsets
and upper reduced subcosts from (19.9), (19.8) and Lemma 21.2.
Take these controls with the required high probability before
$\xi$. To compare the old and moved ends, cut each middle piece
at columns a distance $d\asymp\sqrt{\xi}s$ inside the end
columns. Use the same cut columns in the two problems. First
hits in the respective interval give the cuts. By
\eqref{eq:order} a drawdown of $d/4$ is absent as $s\to\infty$
at fixed $\xi$, so the retained middles stay inside the
necessary faces. For an end chord of length $d$ and
offset increment $z$, the old piece has reduced cost bounded
above by $C_HQ_s$. By (19.7),
\[
 K(d,z)\le C_H Q_s+C_{\epsilon,H}(1+\log(1/\xi))^{C_\epsilon}Q_d
\]
on a high probability event. For this estimate apply Lemma 19.2
in $O(1+s/d)$ windows with a logarithmic tail allowance to
a sufficiently large power. Endpoint offsets in units $W_d$
give only an additional logarithm of $s/d$. All relevant slopes
are within the range of (19.8) for $s$ large at fixed $\xi$.
By curvature $K(d,z)\asymp z^2/d$ there. When the end moves,
the change in $K$ is bounded by
\[
 C\left(\xi s z^2/d^2 + \xi W_s |z|/d + \xi^2W_s^2/d\right)
       =o_\xi(Q_s).
\]
This follows by differentiating the norm remainder using the
bound on $g_0''$, with the cut length still comparable to $d$.
The last estimate is in the order $s$ large at fixed $\xi$,
then $\xi\downarrow0$. Subtract the lower estimate for the
old end piece from the upper estimate for the new strip
connector. Each replacement costs at most
$O(\epsilon C_H Q_s)+o_\xi(Q_s)$ in extra reduced cost.
The same calculation at the right end uses forward costs.
Put $e_s=O(\epsilon C_H Q_s)+o_\xi(Q_s)$ for the error per
connector. Graft the middle of $\alpha[x,y]$ onto $x',y'$ by
two short connectors in the strip of the new faces.
Comparison with this walk gives $A(\beta)\le A(\alpha[x,y])+2e_s$.
Grafting the middle of $\beta$ onto $x,y$ gives a walk of
reduced cost at most $A(\beta)+2e_s$. The connectors and
retained middles lie in the graphs of the corresponding
comparisons. Replacing $\alpha[x,y]$ by the second walk
therefore adds at most $4e_s$ in slack, with the same endpoints
and the tangent terms telescoping.
The choice is the slack tolerance, then $\epsilon$, then $\xi$,
then $s$. The calculation applies between any exterior vertices
on $\alpha$ in the bands used next. Erasing the walk cannot
delete a buffer visit on the simple retained middle. A deleted
original closed interval doing so reaches a join a distance of
order $s$ away. Erasing its portion to a distant vertex and
using \eqref{eq:loglength} would cost order $s$, exceeding the
available slack.

To force the meetings simultaneously, in bands
$[s/8,s/5]$ and $[4s/5,7s/8]$ use the last-left to first-right
crossings of $\alpha$. Use Corollary 20.4 with compact
allowances in the units of these bands and in deterministic
finite windows containing all controlled crossings. Take the
two fractional vertex covers $a,b$ by a measurable finite
linear program. They use only edges outside the middle half.
Their product mass is bounded by a fixed $M_0$ with arbitrarily
high probability. For each deterministic support pair price it
alone in Lemma 21.5 in the outer strip. Conditional on the
exterior, the mean bad product mass, on the mass cutoff and
intersecting the common control event, is at most $M_0J^{-d_1}$.
Use Markov's inequality and pay separately for failure of the
common control. When bad mass is below one, every controlled
$\alpha$ carries a good pair. For each such pair the substituted
simple path has the small slack and satisfies (21.4) at
parameter $J$. The same good pair works for every substitution.

Choose the parameter $m_*$ of Proposition 21.8 large for the
two fixed buffers and the desired failure. Then choose $J$ with
$W_s/J\le m_*^{-2}W_{\rm buffer}$, with the fixed scale ratios,
and large enough for the control and bad-mass estimates. Use
the mesh $\lceil J^{40}\rceil$ of Lemma 21.5 with a fixed interval
in the middle half containing both buffers. Prescribe slack at
most $J^{-L_0}Q_s$ above. Take $s$ sufficiently large for the
two separation estimates. Joint diameter now holds on all
visits of the crossings extracted from the two original paths
in each buffer. Both costs and offsets fit Proposition 21.8
by the compact cutoff and the choice of $m_*$. They share an
edge in each buffer. A vertex of each edge gives the meetings.
Fixed margins and \eqref{eq:order} give the order, keep the
intervening pieces inside the graphs, and bracket all visits
of the protected region. This proof uses the conditional
estimate at deterministic pairs before taking the exterior
weighted sum.

Apply the comparison to the high crossing of length $3N$
between its third cuts. Use a finite deterministic grid of
endpoint pairs on the two inner faces at the comparison
accuracy. Buffers can be placed strictly outside the central
third of the inner strip, which we protect. The compact and
geometric errors cost less than $p_0/2$, with a grid independent
of score accuracy. The selected inner optimizer receives the
outer alternative between the meetings in \eqref{eq:recipient}.
By \eqref{eq:upperinterval} on the outer crossing, its
intervening sum is high up to the total outer deficit and an
$o_{\PP}(N)$ error. Use the two-complement bound on the inner
path to pass to arbitrary subintervals of the protected
region. Thus for any $a>0$ and every sufficiently large $N$
one deterministic compact pair has a selected path satisfying
\begin{equation}\label{eq:high}
 S_f(P[i,j))\ge u(x_j-x_i)-aN
\end{equation}
for every ordered pair of visits with columns in the protected
region, with probability at least $p_1>0$, independent of $a$.
In detail, take the initial deficit below $aN/4$, absorb the
uniform upper errors and \eqref{eq:recipient}, and pigeonhole over
the fixed grid. The resulting event concerns the selected inner
path and its scores in the sampled field. The outer construction
proves its unconditional probability bound. The selected inner
path is the recipient because its score needs a lower bound.

\subsection{Insertion and decoding}\label{sec:insertion}
Suppose the lower half of Proposition~\ref{prop:strip} fails with
probability at least $p_*>0$ along a sequence of $r$. Remove small
fixed fractional end intervals of width $\zeta r$ from the low
selected path, using first hits in path order. Their combined
deficit is at most $2(C+|u|)\zeta r+o_{\PP}(r)$ by
\eqref{eq:order}. Divide the remainder into a fixed number of
intervals of width about $hr$, with $0<h\le\zeta/100$.
Accounting for the finite padding cost, one interval $I$ along
a subsequence has a low full selection with probability at
least $p_L>0$ and
\begin{equation}\label{eq:low}
 S_f(P;I)\le u|I|_{\rm hor}-g_*r
\end{equation}
for $g_*>0$. This event is existential over the endpoint
window but uses the whole-score selection for each pair.

Center an interval of length $10hr$ on $I$, with its ends
called gate times. Clip the low donor to the genuine
last-left to first-right crossing of the concentric interval
of length $30hr$, rounding with equal thirds. It fits inside
the donor with room. The clipped path minimizes in the
face-omitted graph by primary substitution. First hits at the
gate times, buffers and core are in it in order, by
\eqref{eq:order}. Endpoints and subcosts have fixed compact
cutoffs in the clipped units with arbitrarily high probability.
The gate times are its thirds. Put the comparison buffers
just outside $I$, between distances $\delta_0r$ and $2\delta_0r$
from either end. Choose $\delta_0\ll h$ so the combined score
and horizontal-density cost of the four end adjustments
(two on each path) by \eqref{eq:order} is less than $g_*r/4$
apart from $o_{\PP}(r)$. The two meetings of
Section~\ref{sec:meet} will surround these original low cuts.
The original full selected donor is the recipient for
\eqref{eq:recipient}.

\paragraph{The neutral experiment.}
Use $N=10Kr$ and slots of width $10r$ in the length-$N$ high
problem of \eqref{eq:high}. Test slots wholly in the central
fifth, leaving spare margins inside the protected region.
For each fixed slot and terminal bin of width $W_{10r}$ choose
an integer translate of the low problem on columns $[4r,5r]$
in slot coordinates, with reference offset given by the bin.
In the old field $X$ redraw the marked edges with both endpoints
in
\[
 B=\{3r\le x_1\le6r,\quad |\text{offset from the bin line}|\le H_2W_r\}
\]
to obtain the neutral field $Y$. For the fresh test restrict
donor candidates to the inner half-width of this box in their
strip. Their full spatial windows lie in $B$ for large $r$,
including at donor faces, and each whole padded word is
available. For each allowed pair use the original selection
rule on this restricted family. The fresh event $L$ is that
there is a low core as in \eqref{eq:low}. Choose the first
successful pair in a fixed enumeration. In an iid neutral
sample all primary minimizers for the full donor problems
are confined to the half-width with arbitrarily high probability
by (19.9) and Lemma 21.2. So the primary families and decisions
on this event agree. Since $L$ is fresh, $\PP(L\mid X)\ge p_L/2$
for large $r$. The disagreement with full donor choices is a
separate neutral failure. Even their full scores use only the
transversely infinite slot.

Use a small fixed loss fraction $\theta$ for the old slot
tests, and $H_3$ for the old retained endpoints about their
bin lines, losing at most $\theta K$ slots by
\eqref{eq:stripcount}. Increase $H_2$ for confinement and
space around the gate choices. At the two fixed gate times
round the selected donor's offsets to a finite transverse
mesh. Choose gate longitudinal and transverse widths and
mesh small enough in the clipped comparison units so that
\emph{any} vertices in the two gates are admissible moved
ends. The widths are positive fixed multiples of $r,W_r$.
There are at most $M_g$ gate pairs per bin, independent
of $K,r$. Selecting the donor endpoints determines its gate
pair, which is the only part of that selection in the label.

With $b_0=CQ_r$, impose the following internal slot controls.
In both fields use lower bounds $-b_0$ for all segments with
ends in $B$ in either order, and for the old-allowance
crossings. Use upper reduced-cost bounds $b_0$ for connectors
from each allowed left site to $B$, from $B$ to each allowed
right site, and between forward ordered vertices of $B$
separated by at least $\kappa r$, say $\kappa=h$.
The bounds follow from (18.9) on finitely many cells and
(19.8) on comparable forward separations with compact offsets.
In particular the slope restriction of (19.8) holds at
large $r$. The gate gap is about $10hr$. Gate widths and the
drawdown tolerance are below $hr/10$, further decreased
for buffer and clip margins. Each required forward connector
below fits this threshold. All neutral primary segments
between possible gate vertices minimizing in the clipped
strip have compact offsets, controlled subcosts and order,
by (19.8), Lemma 21.2 and \eqref{eq:order}. The strip between
a pair's own faces provides an upper cost bound and is
contained in the clipped graph. In particular
use an offset bound $H_4W_r$ and enough control for the short
adjustments at the core. Impose also the logarithmic zero-piece
test and the moving comparison on the clipped strip.
The controls for all gate vertices can use a fixed enlarged
range before fixing the mesh.

Let $F$ be the union of neutral failures, including disagreement
and failures of the clipped comparison. At a deterministic
slot and bin, choose the confinement cutoff, geometry and
connector controls so that $\PP(L\cap F)<p_\theta p_L/16$
and the old control failure has probability below $p_\theta/4$.
These choices are possible by the simultaneous results above,
making $r$ large last. The order and short-adjustment tests with
fixed positive tolerance also have vanishing losses in the
controlled graphs. All tests assert internal properties,
including the version of \eqref{eq:loglength} needed there.
Markov's inequality gives a slot-only old test
\[
 \PP(L\cap F\mid X)\le p_L/4
\]
with failure probability at most $p_\theta/4$. It depends only
on old slot edges after integrating out the fresh variables.
Apply the strip-list estimate to this test and the old controls
\emph{before} reading bins on the selected old path. For each
passing old slot and bin the conditional probability of a
usable neutral donor is at least $p_L/4$.

\paragraph{A fixed-label change of law.}
In each gate require an internal crossing with reduced cost
$\le-DQ_r$, for $D>10C$. Divide its fixed longitudinal width
$\rho_g r$ into $k$ near-equal strips. Lemma 21.3 between
rounded anchors gives a positive-probability saving on each.
For large fixed $k$ their tubes fit in the gate, and the
total saving is at least $c\rho_g^{1/3}k^{2/3}Q_r$.
Use the face-omitted independent substrip events.
Each decreasing weight event therefore has probability
at least $p_2>0$ for large $r$, uniformly in the fixed choices.
The gates are disjoint.

Generate the neutral weights in $B$ by quantiles at iid
uniforms, and use separate uniforms for conditional labels
given each weight. A regular conditional sampler exists on
the standard Borel mark space. For a fixed gate pair condition
on its two decreasing events by sequential conditional
quantiles. Given an already tilted prefix, integration over
the remaining coordinates makes the likelihood of the next
coordinate a nonincreasing function of its value. Weighting
by this likelihood increases the probability of every lower
half-line, by positive covariance of two nonincreasing functions
of one variable. Hence the conditional quantile is no larger than the original quantile
at the same uniform. Reuse the conditional label uniforms.
This preserves labels at unchanged weights and gives $Z\le Y$
in time with equality outside the gates. The uniforms are
available before filtering. If one starts from weights, one
can equivalently randomize the probability integral transform
inside its CDF jumps.

Run this experiment for a fixed label $d'=(\text{slot},\text{bin},
\text{gate pair})$ \emph{without} the selection filters.
The neutral marginal is iid and the final marked marginal
is iid conditioned on the two gate events. In particular,
for every output event $E'$,
\begin{equation}\label{eq:change}
 \PP(Z_{d'}\in E',\ \text{any filters for }d')
                   \le p_2^{-2}\PP_{\rm iid}(E').
\end{equation}
For each fixed slot and bin one may use the same neutral
array for every gate choice. Restrict the experiments to the
old selected bin and then the gate pair chosen by the neutral
donor. On usable neutral success the chosen experiment
inherits descent and the two events almost surely. This step
uses no independent multiplication of the donor probability
by gate probabilities. The comparison of fields by descent
is between $Z$ and $Y$.

\paragraph{Forcing both gates.}
Let $\gamma,\gamma'$ be the old and final selected optimizers
in the deterministic high strip problem. Impose the fixed
drawdown tolerance on both. The payment for final-field
errors is given below. Write $L_0,R,R_0$ for the old reduced
costs before, on and after the retained slot crossing, with
endpoints $A_-,A_+$, and $F_0=L_0+R+R_0$. Let $F'$ be
the new global reduced cost. In the whole slot define $G_i$
as the greatest saving $-A_Z$ of a walk between any two
vertices of gate $i$, avoiding every vertex of the other gate.
Allow either order of endpoints and zero length.
Erasure and (2.1) give attainment for this finite endpoint
set, also in the changed field by \eqref{eq:change}. Each
$G_i\ge DQ_r$. Three connectors in $Y$, which remain as
cheap in $Z$, join maximizers for the two gates in order
to the old retained ends. The old prefix cannot visit $B$
before its last visit to the left face, and the suffix
cannot return to $B$ after the first hit of the right face,
by the drawdown cutoff. Since $R\ge-b_0$, the resulting walk gives
\begin{equation}\label{eq:plus}
 F'\le F_0-R+3b_0-G_1-G_2\le F_0+4b_0-G_1-G_2.
\end{equation}
Thus $\gamma'$ visits $B$. Let $v,w$ be its first and last
vertices there, and $P,S$ the reduced costs of the exterior
prefix and suffix with these endpoints. They use old edges,
including the entering and leaving edges. In $X$ extend the
prefix to $A_+$ and the suffix back to $A_-$. Primary
optimality gives
\begin{align}
 P+b_0&\ge L_0+R,& b_0+S&\ge R+R_0,&
 P+S&\ge F_0+R-2b_0\ge F_0-3b_0 .\label{eq:exterior}
\end{align}
The $v,w$ portion stays in the slot by the margins.
Separate each gate's entire first-to-last visit interval,
including excursions. Drawdown excludes interlacing and
reversed order. The remaining portions use neutral edges
between vertices of $B$, hence cost at least $-b_0$ apiece
in reduced units. The $v,w$ portion costs at least $-b_0$
if neither gate is touched, at least $-G_i-2b_0$ if only
gate $i$ is touched, and at least $-G_1-G_2-3b_0$ if both
are touched. These statements include a single visiting
vertex as a gate interval. Equations \eqref{eq:plus} and
\eqref{eq:exterior} rule out the first two cases, since either
the sum of savings would be at most $8b_0$ or the missing
one at most $9b_0$. In the last case cancellation of the
two actual savings gives $P+S\le F_0+7b_0$. Now
$w_1-v_1\ge\kappa r$ by the gates and the drawdown bound,
so they can be joined in the old slot at reduced cost
$\le b_0$. This produces an old walk of slack at most $8b_0$
with the actual new exterior.

\paragraph{Reading the low core.}
The part from the last vertex of gate one to the first
vertex of gate two uses neutral edges and lies inside the
clipped strip by the drawdown cutoff and margins. It is
primary minimizing in that clipped graph, where excursions
past the two gate vertices' columns are allowed.
A cheaper neutral competitor in the global graph would
remain cheaper after the gate decreases and would give a
contradiction by substitution as a walk. Apply the neutral
moving comparison to the clipped donor and this segment.
The pieces between the two meetings lie in the original
inner graph, with equal primary cost there in $Y$. All
spatial windows of the compared new piece miss the changed
gates. Use the original full low selection in $Y$ as recipient
of \eqref{eq:recipient}. The clipped crossing and the new
gate-to-gate segment give the meetings and primary equality.
The whole low selection gives the score comparison, bounding
the new sum \emph{above} by the donor sum between the meetings
up to logarithmic error. The first hits at $I_-,I_+$ on both
full paths are between those meetings. An earlier hit before
a left buffer would require a drawdown greater than the
fixed margin. The short adjustments cost less than $g_*r/4$
plus vanishing or budgeted errors. With slack in these
choices, \eqref{eq:low} gives
\begin{equation}\label{eq:decode-low}
 S_f(\gamma';I)\le u|I|_{\rm hor}-g_*r/2 .
\end{equation}
The first core offset is at most $H_4W_r$ from the bin line
by the neutral control on all gate-to-gate optimizers.

\paragraph{Protecting remote cores.}
Fix a small $\eta>0$. For sufficiently large $K$ use a
deterministic grid in the old protected interval, with
positive-width buffers of width and spacing comparable to
$\eta N/20$. For each side having tested cores at distance
greater than $3\eta N$ from the changed slot, choose an
inner buffer at distance between $\eta N/3$ and $2\eta N$
from the slot and an outer buffer in the spare margin of
that side. These buffers bracket the tested remote cores
on that side. The list size depends on $\eta$ alone.
Use Theorem 21.1 in $X$ with the single deterministic global
pair for this list. The slack of the joined old walk divided
by $Q_N$ is at most $C'C(10K)^{-1/3}$. Increase $K$ at fixed
grid to make the joint contact failure small. Erase the walk
first. A deleted interval crossing a join involves the
connector in the slot, since the exterior pieces belong to
the same simple path and are disjoint. The two remote buffer
crossings on each used side survive, since an erased
interval reaching them would require a return across their
fixed margin to the slot. In particular all edges there of
the erased path come from the actual corresponding exterior.
Contact with $\gamma$ in both buffers gives two ordered
meetings on the original paths. The portions and all their
windows between them avoid $B$ on both paths. They therefore
have equal primary cost by mutual substitution in $X$ and
$Z$. The small-slack walk served only to find the meetings.

Use the final global selection as recipient of the old high
portion in \eqref{eq:recipient} to bound the new score from
below. The old score obeys
\eqref{eq:high} because both meetings are protected.
Use \eqref{eq:upperinterval} on the two complements of each
remote core in the new parent interval, subtracting their
upper bounds from the lower bound on the parent. Horizontal
increments add exactly in path order. With
$aN\le g_*r/32$ and upper errors at most $g_*r/32$ each,
all tested remote cores satisfy
\begin{equation}\label{eq:decode-high}
 S_f(\gamma';I_j)\ge u|I_j|_{\rm hor}-g_*r/4.
\end{equation}
The second meeting on a side keeps the lower comparison
inside the protected region where the old score was tested.

\paragraph{Counting successes.}
Let $M$ be the sum of successful subprobabilities of the
fixed-label experiments, where the filters impose the old
high and control events and the old and neutral choices just
described, and the required final controls. With probability
at least $p_1/2$ the old field is high and meets all the
requisite controls for large $K$ and then large $r$.
In particular its global reduced cost is at most
$KQ_{10r}$ except on a small event by (19.9), since
$KQ_{10r}/Q_N\asymp K^{2/3}$. The estimate
\eqref{eq:stripcount}, the independent slot tests and the
old grid comparison leave at least $c_sK$ passing tested
slots for some absolute $c_s>0$ (choose the loss fraction
small compared with the central fifth). Each has conditional
neutral success probability at least $p_L/4$.
Summing first over slots conditional on the entire old field,
each usable neutral sample supplies a single gate label
and contributes its full probability before final controls.
The bins on the charged lists are within $CK$ of the initial
bin, giving $O(K^2M_g)$ deterministic labels. For those labels
the loss from the final controls is at most
$O(K^2 M_g)p_2^{-2}$ times the iid failure probability of the
final drawdown, \eqref{eq:loglength} and \eqref{eq:upperinterval}
tests at the requested accuracies. This tends to zero at
fixed $K$ as $r\to\infty$. The old grid failure was paid once
in the old controls. It follows that
\[
 M\ge c_LK-o_r(1),\qquad c_L=c_sp_1p_L/8 .
\]

Conversely solve the same deterministic problem with the same
selection rule in the output field. A successful index has
\eqref{eq:decode-low} and all its remote tests
\eqref{eq:decode-high}. Two possible indices are within
$C(\eta K+1)$ slots of each other, or one core would have
incompatible scores. There are at most $C(\eta K+1)$
possible indices. At each, the height at the first core
cut is within $H_4W_r+O(1)$ of the original bin line.
The spacing $W_{10r}$ permits at most $M_b=O(1+H_4)$
bins and then at most $M_g$ gate pairs. These are necessary
conditions phrased entirely in the output. Applying
\eqref{eq:change} to their indicators and summing gives
\[
 M\le C_* (\eta K+1),\qquad C_*=C M_b M_g p_2^{-2}.
\]
Here the $O(K^2)$ list bound is used only to pay vanishing
output errors. The height readout is essential to the
upper bound on successful subprobabilities.

Fix the low deficit and widths, comparison accuracies,
local probabilities, connector and gate constants first.
Thus $c_L,C_*$ are fixed before $\eta,K$. Choose
$C_*\eta<c_L/4$, fix the exterior grid, and increase $K$
for its slack requirement and $C_*/K<c_L/4$. Now request
the score accuracy $a=O(g_*/K)$ with small enough coefficient
in \eqref{eq:high}, and send $r$ up the low subsequence.
The lower and upper bounds on $M$ contradict one another.
This proves Proposition~\ref{prop:strip}.

\section{Actual empirical sets}\label{sec:sets}
Fix a finite list of local tests and a finite net of linear preferences
in their span. Choose a small exception fraction $\theta$, then a
large compact window for endpoints and reduced costs so
\eqref{eq:stripcount} loses only $O(\theta m)$ positions.
For sufficiently large \emph{fixed} $r$, apply
Proposition~\ref{prop:strip} to test whether each internal maximum
on the primary family in the window is within the required tolerance
of $ur$ and whether all simple crossings in the window with bounded
reduced cost satisfy the corresponding upper bound. Use the face-count test to transfer
these estimates to and from full scores. Test length $\le Cr$
for all window optimizers, available from (19.9) and
\eqref{eq:lenred}, with $C$ independent of the tolerance
by taking $r$ large after the window. Also test, at every
allowed face site, that simple zero paths in the strip
starting there have length at most $L_r=C_0\log(2r)$.
The failure bound for this last test follows from (2.1)
by summing over the $O(1+W_r)$ sites. Thus every one of
these tests can meet the threshold in the strip-list estimate.

For all paths with $A\le mQ_r$ the length outside retained
good pieces is at most $C\theta l+CmQ_r$, by
\eqref{eq:stripcount}. The upper bounds for each preference
follow on summing, with an $O(m+1)$ seam error. For the
reverse, take one exact free geodesic in this class.
Its good retained pieces are exact strip optimizers by
substitution. For every good piece allow one internal-score
winner per net direction, keeping the other pieces fixed.
All concatenations have exact free time as walks.
An erased original closed interval has zero cost and straddles
a join. Inside a good piece it can delete only part of a zero
prefix or suffix, or the whole piece if all zero. The last
possibility is excluded by $L_r<r$. The total lost good length
is thus at most $2mL_r$. Charge all other erasures to the
exceptional length, and pay for $O(m+1)$ seams and erasures.
The distance from the separately padded vector sums divided
by $l$ to the actual exact sums is bounded by
\begin{equation}\label{eq:rounderr}
 C_f\left(\theta+Q_r/r+(L_r+1)/r+1/l\right).
\end{equation}

Convexifying the vector sums gives the sum of separately
convexified finite lists with a common fixed contribution.
For any point in the convexification round independently in
each list according to its mixing probabilities. The
conditional expected squared error after division by $l$ is
at most $C_fmr^2/l^2$ since each list has diameter $O_f(r)$.
Some realization has error at most its square root. This
is a distance bound for every target point. Each net
direction has its near-maximal support value in the same
list sum, by choosing its winner in every good piece.
This proves actual recovery, with \eqref{eq:rounderr},
once the supports have been identified.

For fixed direction $v$, the candidate supports are
$u(q,\xi\cdot f)/\sqrt{1+q^2}$, with the tests transformed
by any lattice symmetry used for the chart. On deterministic
central endpoints the exact sets are bounded by (2.1)
and shape. Apply the support estimates on a countable dense
net of directions in the vector space, and take tolerances
down in the order tolerance, fraction, window, fixed block
size, then displacement. All subsequential convex-body
limits have the same supports on a dense family. This yields
a deterministic convex compact set and identifies its support
also for any other fixed scalar direction by intersecting its
event. The chart descriptions agree by testing a common
central sequence.

At fixed accuracy the chosen $r$ and net at $v$ work throughout
a deterministic neighborhood. Require
$\mu(w)-\ell(w)<w_1Q_r/(10r)$ and a sufficiently small
change in the horizontal conversion factor, where $w_1>0$
is the horizontal component of $w$. From (1.2) and a
polynomial union, the shape error is $o(n)$ uniformly over
endpoints and starts $|x|\le n^k$. Thus both exact and
sublinear-excess paths in that neighborhood qualify for
the strip-list budget eventually. At each fixed $w$ testing
its own central deterministic sequence identifies its
body within the prescribed error of that at $v$. This proves
continuity, using the common mass bound to pass from nets
to all supports. A finite subcover at each accuracy followed
by a countable intersection gives the simultaneous direction
statement. At fixed block size and tolerance the strip-list
errors are exponential in $l/r$ and summable after any
polynomial union of translated starts. Length and shape
estimates are also summable under that union. The same
restrictions bound all endpoints without prescribing the
last height bin. On this event sublinear slack permits the
upper estimate along any sequence, including a random one.
The substitutions for recovery used an exact reference
and produced exact paths. No estimate that only bounds a
linear or sublinear time error is used to assert exactness.

Use now a countable dense family of continuous cylinders on
$Y$, including $1$. Finite measures with bounded mass form
a compact metric space in the weak topology here.
Every subsequential Hausdorff limit of the exact record sets
has the specified finite projections. Compact sets with the
same finite projections agree by nested finite matching
conditions. The same argument using convexity of the
projections puts convex mixtures in the set. This gives the
body $\K_v$ and its continuity by compactness and continuity
of the projections. It also gives the outer inclusion for
near paths. The inclusion of exact paths gives the inner
one for all nonnegative slack.

We include details to justify all local Borel tests and the unbounded
time coordinate. Fix $M$ and consider paths of length at most $Mn$.
For a field event in a radius-$R$ box of iid probability $p$,
more than $C(R+1)^2j$ occurrences give $j$ origins with disjoint
boxes, listed in path order. The sum of successive lattice
displacements in $\ell^1$ norm, starting at the initial vertex,
is at most $Mn$. The count of lists is at most
$4^j\binom{\lfloor Mn\rfloor+2j}{2j}\le(C_Mn^2/j^2)^j$.
Thus the probability of so many occurrences is at most
$(C_Mn^2p/j^2)^j$, with the event empty for $j>Mn+1$.
Take $j$ the ceiling of a sufficiently large multiple of
$n\sqrt p+\log(2n)$, also for polynomially moving starts.
This gives summable bounds and may be used for $O(\log n)$
prescribed events at scale $n$.

On a countable base of finite unions of open sets of each
finite field window, this estimate and Portmanteau bound
the marginal mass of a weak limit on an open set of iid
probability $p$ by $C_M(R+1)^2\sqrt p$. Increasing unions
and outer regularity extend the bound to every Borel set.
Hence all finite marginals of the limiting laws are absolutely
continuous relative to the corresponding iid marginals.
In particular weights are finite and the label-time relation
holds. For a given bounded local Borel test, for each of
its finitely many words use Lusin approximation in the field
coordinates by continuous functions with the same supremum
bound. Use the visit estimate on the union of the exceptional
field sets. On a prescribed countable sequence of such
approximations the error vanishes uniformly on all linearly
long paths and on their limit measures. This proves convergence
of the adjoined integrals, also for mixtures, and their
continuity on the graph of $\K_v$. In particular the
Borel set used as a coordinate is fixed before taking the
probability-one event. An event valid for all bounded Borel
label functions would fail, since in a given sample the
countable set of its edge labels contains every observed label
and has zero mass in every limiting label measure.

For the current time and other integrals dominated by the sum of
a fixed finite window of weights use its exponential moment.
In the polynomial boxes associated to $|x|\le n^k$ and
length $\le Mn$, the maximum of this envelope $Y_0$ is
$O(\log n)$ eventually by the exponential tail. Use the
visit bound on $Y_0>2^j$ for the relevant dyadic levels.
After division by $n$, the tail above $2^J$ is bounded by
\[
 C_{M,R}\sum_{j\ge J}2^{j+1}\PP(Y_0>2^j)^{1/2}+o(1).
\]
The same summable series bounds the limit by the marginal
estimate. Truncation therefore gives uniform integrability
on linearly long simple paths, including arbitrary paths
with no cost restriction.

The fraction of records padded at any fixed word index vanishes.
A finite repeated-vertex word has zero mass because exact paths
are simple. Strict improvements of a finite segment by one
specified finite competing word give relatively open violations
at finite weights and are absent on exact records with that
segment present. A countable union proves optimality of all
finite segments under the limits. Advance translates by the
current step and shifts the word, using the zero translation at
padding. It is continuous on the compactified space and
telescopes over records, so the limit is invariant. Finally
$1\le a(\lambda)\le C$. The normalized probability body is
compact and convex. Convex combinations in probability units
are obtained by changing the displacement mixture coefficients
inversely to the respective masses. This completes
part~1 and the support assertions of Theorem~\ref{thm:main}.

\section{Arithmetic of exact ties and variational realization}
Write $A_+$ for the set of distinct strictly positive atoms.
For a bounded unoriented single-edge label test $b(U)$, its
displacement-normalized set of sums is a singleton in one,
equivalently every, direction precisely under the following
three conditions.
\begin{enumerate}
\item on a zero fiber of positive probability $b=0$ almost surely,
\item on each $x\in A_+$ the score is almost surely a constant $b_x$
conditional on $X=x$,
\item for every finitely supported integer relation
$\sum_{x\in A_+}k_xx=0$, one has $\sum_{x\in A_+}k_x b_x=0$.
\end{enumerate}
There is no condition on the nonatomic part. Indeed, for
two fixed simple paths of equal cost condition on every
weight except one in the symmetric difference. Its required
value is fixed by those weights. A countable intersection
over paths shows that only atomic values can appear in
symmetric differences of tied paths. Common edges cancel.
The three conditions force equal sums at finite exact ties
and the empirical theorem gives the singleton.

For necessity we detail the exchanges. We use
Jacquet's pattern theorem~\cite[Definitions 1.1--1.2 and Theorem 1.4]{Jacquet}.
For a valid finite weight pattern, outside an exponentially
small exception in displacement every geodesic takes linearly
many translates. The minimum-atom condition is precisely
the usefulness required there, and the exponential moment
implies the required moment for the minimum of the incident
times. We use boxes with distinguished endpoints on faces
having distinct outward normals, with positive probability for
the specified internal event. A taken pattern has a geodesic
subpath between those endpoints lying inside the box.
In the positive patterns below, every edge of each internal
optimizing alternative has positive weight. Such an alternative
can replace the taken portion in either orientation. A new
repetition would enclose a closed interval using an inserted
positive edge, contrary to optimality. Greedy packing leaves
linearly many vertex-disjoint boxes, chosen with a
weight-only path and a weight-only rule.

For variation within a positive atom, take a unit square
with four weights equal to $x$ and diagonal endpoints. The
two route sums compare two pairs of independent conditional
scores and their difference has positive variance. For the
zero atom use $[0,3]^2$ with endpoints $(0,1),(3,1)$, set
the straight route and the three-edge detour around its
middle edge (up, across, down) to zero, and require all
remaining internal edges positive, as in the protected
zero patterns of \cite[Section 4.1]{Jacquet}. The zero
component within the box meets its boundary only at the
ends and has a unique internal neighbor at each end.
An exterior visit to its interior before the first end
would have a zero subpath to that end, by optimality and
the zero connection. Its first boundary arrival can only
be that end, since the other end is later on the simple
path. The visit to its internal neighbor would then repeat
that neighbor on the taken route. The same argument
backwards excludes visits after the last end. Thus the
zero exchange is simple. The difference compares three
independent zero-fiber scores to a fourth. It has positive
variance for a nonconstant law and equals twice the value
for a constant law, up to sign.

For a nonzero positive relation split its positive and
negative terms into lists of equal cost, then double them
so the length difference is $2D_0$ with the longer list
first. Let $a_0,c_0$ be the smallest and largest entries,
so $0<a_0<c_0$. In a large square of side $L$ use opposite
corners and the bottom-then-right and left-then-top routes.
On the first, put an inward rectangular detour of height
$D_0$ into the middle third of the bottom, taking the
longer list within the middle horizontal run of the detour.
Take the shorter list strictly in the middle third of
the top. Fill the two routes with $a_0$ elsewhere, with
equal numbers of fillers, and all other edges with $c_0$.
For $D_0=0$ use the straight bottom. The two routes cost
the same. On their union the prefix potential differs from
$a_0(z_1+z_2)$ by at most a constant $C_0$ independent
of $L$. For pairs separated by at least $2C_0/(c_0-a_0)$
the potential difference is at most $c_0$ times their
$\ell^1$ separation. For closer pairs on one route the
intervening portion is coordinate monotone when $L$ is
large, since the opposite vertical runs of the detour
are far apart. Closer pairs on different routes are near
a common corner with only fillers, giving the same bound.
Every off-route excursion thus pays at least the
potential change, and route edges also satisfy this
inequality. Both routes minimize within the box.
With constant positive-fiber scores, the doubled relation
gives a deterministic score gap when condition 3 fails.

Conditional on all weights the labels in the packed boxes
have independent conditional distributions. Each of the
first two exchanges with nonzero score variation has gap
at least a fixed positive constant with fixed positive
conditional probability. A binomial bound yields linearly
many such boxes outside an exponentially small conditional
error. Use the higher choice on all those boxes for one
path and the lower for a second, with the same exterior.
The deterministic exchange has the same conclusion directly.
Sum the errors over the endpoints and pass to the joint
body. This gives a width bounded away from zero uniformly
in direction. In a finite vector of single-edge scores
the parallel space of the affine hull is the span of the
essential zero-fiber score vectors, the centered essential
positive-fiber score vectors, and the relation vectors of
the positive conditional means. This is the annihilator
description supplied by the three scalar tests.

For clarity the four weight and length normalizations are
as follows. The positive edge-time measure normalized by either
displacement or positive count is unique exactly
when $A_+$ is rationally independent. The positive count
per displacement is unique exactly when all finite integer
relations on $A_+$ have coefficient sum zero. For uniqueness
of the total step count per displacement require that
count condition and $\nu\{0\}=0$. For uniqueness of the
full edge-time measure per displacement or the full
edge-time probability per step require rational independence
and $\nu\{0\}=0$. These statements concern convergence of
the attainable sets to singletons.

To check the normalizations, the positive mass is bounded
below uniformly on exact paths by $T_*/n\to\mu(v)>0$
and uniform integrability of the time. Discarding times
in $(0,\varepsilon]$ costs vanishing mass as
$\varepsilon\downarrow0$ by the marginal and visit bounds,
and the indicator at zero is a local Borel test. The
normalizations therefore pass to the limit. If a positive
relation fails independence, flipping disjoint copies
adds a fixed signed positive-histogram difference per
copy with both signs on its finite support. The limiting
difference also has both signs, so the two positive
measures cannot be proportional. This proves the claim
even after division by positive count. The count criterion
is the single test $\mathbf1_{X>0}$. The protected zero
exchange changes the count of zeros by two per copy and
leaves the positive measure fixed with mass bounded below.
It changes both the full probability and full count.
When zeros are absent the positive and full versions coincide.
The limiting range of each count is the full interval
given by its projection of $\K_v$. For uniform labels
the full displacement-normalized label measure is unique
exactly when there are no weight atoms. The score $U$
is nonconstant on each positive-probability positive
fiber, and fails the zero condition if that fiber occurs.

For Bates's label problem, use precisely the iid uniform
realization and the coordinatewise floor $[jv]$ of
\cite[Section 2.1]{Bates}. Lemma 6.3(a) there identifies
the random constraint $\mathcal R^v_\infty$ with all finite
weak subsequential limits of $|z|^{-1}\sum_{e\in P}\delta_{U_e}$
on simple paths from zero with direction tending to $v$.
Weakly converging sequences automatically have bounded
mass. By the preceding Lusin and tail arguments, along
any such sequence with limit $\sigma$,
$T(P)/|z|\to\int\tau\,d\sigma$. For this application
the approximations are functions of the current label
and the tail estimates use incident weights. Therefore a
limit with integral $\mu(v)$ has a representing sequence
of sublinear excess by shape, and belongs to the exact
label projection of $\K_v$. Conversely exact realizations
have integral $\mu(v)$ and are in the random constraint.
For each fixed $v$, Bates's Theorem 6.4 identifies the
constraint with the deterministic $\mathcal R^v$, and
(2.6)--(2.7) give its minimizing slice. Both sides of this
last slice equality are deterministic, so it holds for
every direction. The simultaneous event for the empirical
sets realizes every minimizing label measure along the
whole floor sequence, including its zero fiber. The same
two inclusions characterize $\K_v$ as the minimizing
slice of the random constraint of all weak record limits,
with the objective the current edge time.

\section{Constrained entropy}\label{sec:entropy}
For an invariant record probability $\eta$, translation of the
field by the past word is invertible given that word. The chain
rule and invariance give
\[
 H_\eta(D^L\mid\omega)
 =\sum_{i=0}^{L-1}H_\eta(d_0\mid\omega,d_{[-i,0)}).
\]
The summands decrease to the conditional entropy given the
entire past by martingale convergence. The rate is the
infimum of the normalized block entropies, as used in
Theorem~\ref{thm:main}. For fixed $L$ take increasing finite
cylinder partitions $B$ of the field generating its Borel
sigma-field, with threshold boundaries null for the iid
marginals. These boundaries are null also for the limiting
field marginals. Finite conditional entropies weighted by
mass are continuous there, with the convention $0\log0=0$.
Refining the partition and infimizing in $L$ shows that
$h$ is upper semicontinuous on the compact graph of the
directional bodies. To see affinity, take a binary mixture
of invariant probabilities. Revealing the mixing label changes the
length-$L$ conditional entropy by at most $\log2$. Divide by $L$ and let $L$ increase. For finite
measures the probability mixture coefficients are proportional
to their masses, and multiplication by the total mass
gives affinity with the original coefficients.

\subsection{Coding upper bound}
In a fixed field let $p$ be any distribution of allowed paths.
It is encoded by length and letters. For each of the $L$
offsets, group the letters after the offset into full
$L$-blocks with two incomplete fragments. The length and
fragments cost at most $\log(Cn+1)+2L\log4$ in entropy.
At each block start the revealed past and sample specify
the translated field. Forgetting information down to a
finite field partition $B$ gives an upper bound on its
conditional entropy. Pool the weighted block laws over
lengths, positions and offsets using concavity of the
mass-weighted finite conditional entropy. Each full start
is counted exactly once across offsets. If
$\zeta_n=n^{-1}\EE_p\sum_{i=0}^{M-L}\delta_{r_i}$, then
\begin{equation}\label{eq:entropy-upper}
 \frac{H(p)}n\le\frac{\log(Cn+1)+2L\log4}n
        +\frac{\zeta_n(1)}L H_{\zeta_n/\zeta_n(1)}(D^L\mid B).
\end{equation}
The mass difference from $\EE_p\Gamma_P$ is at most
$(L-1)/n$. If that mixture tends to $\lambda$, pass
to the limit for fixed $L,B$, refine $B$, then infimize
over $L$. This gives $\limsup H(p)/n\le h(\lambda)$.
The conditioning in the limit is under the record law,
on its entire rooted field.

\subsection{The preserved classes and the lower count}
The iid probability of a simple zero word of length at
least $j$ from the root is $Ce^{-cj}$ by (2.1).
The local test for a simple zero path of length exactly
$j$ is measurable in the radius-$j$ box. The marginal
estimate of Section~\ref{sec:sets} gives probability at
most $C(j+1)^2e^{-c'j}$ under every $\bar\lambda$.
Consequently the expected length of the initial zero run
is bounded uniformly, and stationarity at the other end
of a full word gives the same expectation bound on its
terminal zero run.

Fix a finite list $\Psi$ of bounded local tests, with
step radius $w$. For a simple full $L$-word from its
root keep its displacement, the \emph{letters and lengths}
of both maximal boundary runs of zero steps, and the
integer parts of the separately padded sums for all tests
of $\Psi$. Use the floor for negative values as well.
For a word of minimum cost among simple words of its length
and displacement, let $N_L$ be the number of words in this
class also attaining that minimum. The minimum is computed
before imposing the other class data. Put $G_L=\log N_L$
on such words and zero elsewhere, including on padded words.
This is a bounded local Borel test, defined by finite enumeration
in a radius-$L$ field with the test windows added.

The conditional entropy of the class data given the field
is at most $C_\Psi\log(L+1)$. Dimension two gives
$(2L+1)^2$ displacements, the two lengths cost at most
$2\log(L+1)$ and each score bin takes $O_\Psi(L+1)$ values.
Given lengths the boundary letters cost at most their summed
expected length times $\log4$. Write $C_L$ for these class data.
Under the traversal law $\bar\lambda$, conditional on $\omega$ and
$C_L$, the word is supported on the $N_L$ minimum-cost words of
that class. The data are a function of the word and $\omega$, so
\[
 \begin{aligned}
 H_{\bar\lambda}(D^L\mid\omega)
 &=H_{\bar\lambda}(C_L\mid\omega)
   +H_{\bar\lambda}(D^L\mid\omega,C_L)\\
 &\le C_\Psi\log(L+1)+\EE_{\bar\lambda}G_L .
 \end{aligned}
\]
This holds for any traversal law of a target in $\K_v$,
including mixtures. Multiplying by $a(\lambda)/L$ and using
the uniform mass bound gives
\begin{equation}\label{eq:classentropy}
 \frac1L\int G_L\,d\lambda\ge
 \frac{a(\lambda)}L H_{\bar\lambda}(D^L\mid\omega)
      -\frac{C_\Psi\log(L+1)}L
 \ge h(\lambda)-\frac{C_\Psi\log(L+1)}L .
\end{equation}

For an exact realizing path and a fixed offset, replace each
full block by any word in its class, leaving the fragments
intact. Seam locations in space and step indices are fixed,
and time stays exact. If a repeated vertex occurs, its
closed interval must have zero cost and must straddle a
join by simplicity within each piece. Its first and last
partial pieces are covered by the fixed terminal and
initial zero runs. Intervening whole pieces are zero and
thus fixed as well. With the fixed seam locations this
would repeat a vertex in the original word. Hence all
products are simple and the cut indices decode the choices.
For each test the separate block sums change by less
than one per block, with bounded additional seam error.
Thus every output satisfies
\begin{equation}\label{eq:constraint}
 |\Gamma_{P'}(\psi)-\Gamma_P(\psi)|\le
                   C_\Psi(1/L+1/n),\qquad \psi\in\Psi .
\end{equation}
Choose the offset maximizing the log product of class sizes.
It is at least the average over offsets, which counts each
full start exactly once. Consequently the number of
distinct outputs for this offset has log divided by $n$
at least $L^{-1}\Gamma_P(G_L)$. The construction starts
from a single path for the whole target. It therefore
applies to nonergodic target laws without sampling them
by an ergodic theorem.

\subsection{Local counts and weighted deviations}
Take the weak topology, with any prescribed local Borel
coordinates adjoined as a graph in a compact product
using the uniform bound on masses. Let $q(\lambda)$ be the
graph point and $q_P$ the path's analog. For a bounded local
base $g$ write
\[
 R_g(\lambda)=h(\lambda)+\lambda(g),\qquad
 W_n(B)=\sum_{P\in\slack_{xy}(b):\ q_P\in B}e^{S_g(P)}.
\]
Fix a countable family of tests including the determining
cylinders, the adjoined coordinates, $g$, and all $G_L$
constructed for finite sublists thereof. For an open set
containing $q(\lambda)$, use an interior basic neighborhood,
specified with positive margins by finitely many tests
and include $g$ in $\Psi$. Take exact paths tending to
$\lambda$ along the prescribed endpoints. By
\eqref{eq:constraint} all outputs are inside the open set
for large fixed $L$, then large $n$, and have normalized
energy close to $\lambda(g)$. The local Borel convergence
applies to $G_L$ at fixed $L$. Use
\eqref{eq:classentropy} and send $L$ to infinity to obtain
the lower bound $R_g(\lambda)$. For an upper bound consider
radii tending to zero and any sequence of nonempty path
families in these balls. Give them their finite Gibbs
probabilities proportional to $e^{S_g}$.
Their mixtures tend to $\lambda$, and
\[
 n^{-1}\log W_n(\text{ball})
       = n^{-1}H(p)+\EE_p\Gamma_P(g)
       \le h(\lambda)+\lambda(g)+o(1)
\]
in the limiting upper sense by \eqref{eq:entropy-upper}.
The Borel integral passes by the uniform approximation in
Section~\ref{sec:sets}. A diagonal contradiction gives, for
each positive error, a fixed neighborhood with this upper
bound plus the error eventually. Points off the body have
eventually empty neighborhoods. A finite cover of a closed
set and the lower argument give
\begin{align*}
 \liminf n^{-1}\log W_n(O)&\ge
              \sup_{q(\lambda)\in O,\ \lambda\in\K_v} R_g(\lambda),\\
 \limsup n^{-1}\log W_n(F)&\le
              \sup_{q(\lambda)\in F,\ \lambda\in\K_v} R_g(\lambda)
\end{align*}
for open $O$ and closed $F$, with $\sup\varnothing=-\infty$.
These arguments hold pathwise for every sequence of endpoints
in the stated polynomial ranges and all sublinear slacks.
The lower construction uses only exact outputs. In particular,
if $N_n(\lambda,\epsilon)$ is the unweighted count in a ball
of radius $\epsilon$, for either path family we have
\[
 \begin{aligned}
 \lim_{\epsilon\downarrow0}\liminf_{n\to\infty}
       n^{-1}\log N_n(\lambda,\epsilon)
 &=h(\lambda),\\
 \lim_{\epsilon\downarrow0}\limsup_{n\to\infty}
       n^{-1}\log N_n(\lambda,\epsilon)
 &=h(\lambda).
 \end{aligned}
\]
For a given open neighborhood the block size in the lower
proof is chosen large at fixed neighborhood size. Each block
size stays fixed when passing to large $n$. The pressure is
the log-weight limit at the whole space, and subtracting it
gives the stated rate function. For real coefficients of a
fixed finite family of potentials the test list can include
the family itself. The lower count preserves each of those
tests, and the upper count passes each of their integrals to
the limit. Thus the event works for every coefficient vector.
This proves part~2 of Theorem~\ref{thm:main}.
The total count has rate $\max h$, whereas counts constrained
to a target have rate $h(\lambda)$. For exact paths the
normalized expected log count has the same limit on
deterministic endpoint sequences by uniform integrability.
A prescribed coordinate connection and (2.1)--(2.2)
give an exponential tail for maximum length above $Cn$.
Since the number of words of length at most $M$ is bounded
by $4^{M+1}$, this tail controls also the log count.

\section{Mandatory vertices and selection}\label{sec:selection}
Here the finite Gibbs measures are first taken on the exact
family. Their log sums already have the pressure limit
\eqref{eq:pressure}.

\subsection{Product structure of the exact paths}
Fix ordered endpoints. Direct each edge of the finite union of
their exact paths according to its traversal on those paths,
allowing both arcs at zero. Along each arc the increase in
distance from the start is the edge weight. Thus every directed
walk between the endpoints has exact cost and its erasure
is an exact path. A vertex is mandatory if it belongs to
every such simple path. If all paths visit a set of interior
vertices and pairwise meet there, the set contains a mandatory
vertex. To see this, split its vertices with capacity one and
give all remaining vertices and arcs capacity two. If there is
a flow of value two, use integral augmentation and remove
cycles to obtain two paths disjoint on the set. If there
is no such flow, the set reachable by residual arcs gives
a cut of capacity one, hence a single mandatory split
vertex. The same argument applies to any exact subproblem.

Mandatory vertices have a common order. Otherwise combine a
prefix and suffix through one of two oppositely ordered
vertices to get an exact walk avoiding the other, and erase.
Between consecutive mandatory vertices, every simple plane
optimizer is admissible. Indeed combine it with a prefix
to the first and suffix from the second of a global
optimizer. Each joining vertex occurs only once, by the
common order and simplicity of the middle. A loop straddling
a join would erase a mandatory vertex. The same reasoning
works between any pair of ordered mandatory vertices.
In particular the individual alternatives between consecutive
mandatory vertices each avoid all mandatory vertices outside
their interval. In the product concatenation each join occurs
exactly once, so all products are simple. The cuts are
recovered from the word. This gives a bijection from the
product of the consecutive portion alphabets to the exact family.
If $\ell_i$ is the maximum length in portion $i$, then
$M_{xy}=\sum_i\ell_i$ is the maximum length of an exact path,
and any longest path realizes all these maxima.

\subsection{The length-weighted tail}\label{sec:tail}
We prove, uniformly for deterministic pairs at distance $n$,
for $L\ge1$ and some $\delta>0$,
\begin{equation}\label{eq:gap-tail}
 \frac1n\EE\sum_{i:\ell_i\ge L}\ell_i\le C L^{-\delta}.
\end{equation}
Take the horizontal chart for the actual pair, with horizontal
length $N\asymp n$, slope $q$, and origin at the start.
Choose a longest optimizer by a measurable rule.
Consider the class $r\le\ell_i<2r$ for dyadic $r$, and
width $s=Fr$ for a fixed $F$, say $128$. Use shifted
deterministic strip grids with widths in $[s,2s]$,
merging any short end strips. Four shifts cover each
column at distance at least $10s$ from both ends by
central quarters of unmerged strips. Use the retained
crossings of Section~\ref{sec:strip} and charge the omitted
steps themselves at each shift. A step in the central
quarter on the retained crossing that belongs to this
class has both of its mandatory ends on that crossing.
Indeed their distances along the longest path from the
step are less than $2r$, while the faces are at distance
at least $3s/8-O(1)$. All alternatives in the gap have
length $<2r$ and stay inside the strip. Their splices into
the retained crossing are simple primary optimizers at the
same face endpoints, by the global product argument.
The gap and all its alternatives stay within $4r+O(1)$
of the given column, hence in $[.30s,.70s]$ in slab
coordinates for large $r$.

We give a strip test, for a deterministic terminal bin,
that excludes such a gap from a retained simple strip
optimizer with endpoint offsets $\le C H^2W_s$ and
reduced cost $\le C H^2Q_s$, where $H=r^\kappa$.
Here a gap to be excluded means a pair of anchors with
one between-anchor word of length $\ge r$ among simple
same-time splices, all having length $<2r$, and with
no common vertex for all those splices in the interior
of the gap. The test concerns only internal paths and takes
the alternatives that remain simple upon splicing.
Its sufficiency for a global gap follows from the product.
The small-budget control of Lemma 21.2 gives
\[
 T(P[i,j))\le g_0(q)(x_j-x_i)+O_F(H^2(W_s+Q_s))
\]
for every such crossing. By (2.1) over the deterministic
polynomial box of controlled starting sites, each internal
simple piece of length at least $r$ costs at least $c r$,
off a polynomial times $e^{-cr}$ error. Choose
$\kappa<1/6$, so the displayed error is $o(r)$.
The two anchors then advance by at least $c' r$.
A deterministic mesh with band length and spacing small
compared with $c'r$ puts a complete band between them,
at distance at least $c'r/4$ from either anchor column.
There are only boundedly many candidate bands, each in
the middle half. The same upper bound on subpath cost
rules out a backward increment of $c'r/4$ for every eligible
splice, by nonnegativity of time. Consequently all visits
of a splice to the chosen band lie between the anchors in path order.

Use the early and late exterior bands of
Section~\ref{sec:meet} to find one pair working for all
splices of a retained crossing. The covers now have
budget $CH^2$ in band units and product mass at most
$H^{14}$ off $O_D(H^{-D})$, by the moment bounds of
Corollary 20.4. In Lemma 21.5 take parameter $J=H^a$
and zero slack. The conditional bad mass on common
control is at most $H^{14}J^{-d_1}$ in expectation.
Choose $ad_1>D+14$ with extra margin and apply Markov
at mass $1/2$, paying separately for common control.
Every retained crossing contains a good charged pair
outside the gap. The splices remain simple primary
minimizers between this pair and satisfy (21.4) at
parameter $J$. Thus all alternative visits have joint
column diameter at most $W_s/J$ on the selected band.
For its extracted crossings use Proposition 21.8 with
$m'=\lceil H^b\rceil$, $b\gamma>2$ and $a>2b+2$.
The offsets and reduced costs after extraction are bounded
by $C H^2$ in band units by the small-budget control.
Choose $\kappa>0$ last, small enough that $s\ge J^{L_0}$,
$s\ge\lceil J^{40}\rceil$, $s\gg(m')^2$, and the
sublinear error above holds. The test then fails with
probability at most $C_D H^{-D}$ for, say, $D=12$.
Indeed, any two eligible alternatives must meet in the
band. In its global use the family between the gap
ends is the full set of plane minimizers, all of which
are simple splices, so the cut argument gives a
mandatory vertex for that subproblem, and by the
product a global one. This contradicts consecutiveness.
Equivalently the internal sufficient test asserts
pairwise meetings for the described splices. Independence
between distinct strips is for this internal property.

Use the count \eqref{eq:stripcount} at budget $mHQ_s$
on each shifted grid with $m\asymp N/s$ strips. By
(19.9) the total budget fails with probability at most
$Ce^{-c(Hm^{2/3})^c}$. On the count event only $O(m/H)$
crossings miss the $CH^2$ individual endpoint or cost
budgets. The terminal site is in its bin and the starting
offset differs by at most $|p_j|$ from that site's offset.
A sparse list suffices for the remaining
internal test failures. Let $k=\lceil m/H\rceil$.
The indices and bins of any $k$ failures have total
variation at most $CmH$ from the initial bin. Their
unconditional union probability is bounded by
\[
 \binom{m}{k}2^k\binom{\lfloor CmH\rfloor+k}{k}
                         (C_D H^{-D})^k
                  \le (C_D' H^{3-D})^k .
\]
This counts only the failed bins. Each fixed list uses
independent strip events. If there are fewer than $k$
failures, their number is at most $m/H$ even when
$k=1$. The omitted length and the aggregate length of
the exceptional retained pieces are bounded by
$C(m s/H+m H Q_s)$ by \eqref{eq:stripcount}. Every step of
the dyadic class in $[10s,N-10s]$ is charged by at least one
of the four grids. The bound counts steps on the longest
path, and each gap contributes exactly $\ell_i$ steps on
that path. On failures the count is at most $M_{xy}$.
Use Cauchy--Schwarz and $\EE M_{xy}^2\le C n^2$ from
(2.1)--(2.2). In normalized expectation the bound is
\[
 C\left(H^{-1}+\frac{H Q_s}{s}+H^{-9/2}
       +e^{-cm}+e^{-c(Hm^{2/3})^{c'}}\right).
\]
For $H=r^\kappa$ with $\kappa$ as chosen, this is at most
$C r^{-\delta_0}$ for some $\delta_0>0$ in the range
where $N/s$ is at least a fixed positive power of $N$.
In particular the $e^{-cm}$ count failures are polynomially
small enough in the range below. Each charge in
\eqref{eq:stripcount} used disjoint witnesses on different
pieces. There is no multiplication of two probabilities
for the same length or cost deficit.

For the end margins and larger classes take $J=N^\xi$,
$\sigma=\gamma/16$ and $\varepsilon=J^{-\sigma}$, with
$\xi>0$ sufficiently small below. Use the small-slab
estimate for $r\le\varepsilon N/(10F)$, so $m\ge cJ^\sigma$.
The union of end regions in these classes has size at most
the prefix through the last left-cutoff visit and the
suffix from the first right-cutoff visit at distance
$\lceil\varepsilon N\rceil$ from the ends. On global
control at budget $J^\sigma$, their lengths are
$O(\varepsilon N+J^\sigma(W_N+Q_N)+\log N)=O(\varepsilon N)$
by (19.9), Lemma 21.2 and \eqref{eq:loglength}, using a
polynomial box from the length tail. These prefix and
suffix portions include lateral excursions past the
global faces. The exceptional expected length is polynomially
small by the length moments. The dyadic sum of the
other contributions above $L/2$ is $O(n L^{-\delta_0})$,
up to a term $O(n N^{-c})$ from summing the exponential
count failures.

For larger gaps use windows of length $S\asymp b\varepsilon N$
for a small fixed $b>0$, with disjoint central bands on
a deterministic mesh spaced comparably to $S$ and covering
to within $O(S)$ of both endpoints. For a window with
faces $l,r'$ restrict their sites to the deterministic
height ranges from global control at budget $J^\sigma$.
In a \emph{plane} problem give a pair $x,y$ the price
\[
 T_{\{i_1\le l\}}(0,x)+T_{\{i_1\ge r'\}}(y,z)+\ell(y-x)
\]
and other pairs infinite price. These restrictions designate
half-plane passage times. All prices use only the exterior
of the middle half. Each global optimizer's segment from
its first visit to $l$ to its last visit to $r'$ minimizes
the priced problem. Its approach and exit satisfy the half-plane
restrictions, so pricing by their restricted minima can only
lower their cost. Conversely, the priced value of any middle
path is the cost of a global walk using the two exterior
minimizers. The tangent term in the price converts the middle
reduced cost back to time. The priced value is therefore at
least the unrestricted optimum. Together the two inequalities
give equality for each extracted segment.
The segment contains all its visits to the central band.
Global control gives bound $C_b J^{2\sigma}$ in window
units for the endpoint offsets and upper reduced costs,
by the ratios of $Q_N,W_N$ to $Q_S,W_S$.
The same control bounds the subcosts of the extracted
central crossings in comparable units. Lemma 21.5 at $J$
with zero slack and a fixed central interval gives joint
diameter $W_S/J$, paying separately for failure of the
common control. Proposition 21.8 with
$m'=\lceil J^{1/4}\rceil$ applies on the central band,
since $2\sigma<\gamma/4$. Take $d_1>3+\sigma$ and then
$\xi$ sufficiently small for all scale inequalities,
including $S\ge J^{L_0}$, $S\gg J^{40}$ and
$J^\sigma(W_N+Q_N)=o(S)$. The union over the
$O_b(J^\sigma)$ windows has failure $O_b(J^{-2})$.
A union bound suffices for these exterior-priced problems.

Pairwise meetings and the cut argument now give a mandatory
vertex in each central band. These vertices occur in mesh
order by the global drawdown bound, with horizontal
increments $O(S)$ including the end margins. The cost
between successive vertices is $O(S)$ by the global
subcost control. A polynomial union in (2.1) shows these
simple portions have length at most $C S$ on the longest
optimizer with exponentially small additional loss at
scale $S$. The constant $C$ can be chosen independently
of fixed $b$ by taking $N$ large after $b$, since
$J^\sigma(W_N+Q_N)=o(S)$. Choose $b$ so these lengths are
less than $\varepsilon N/(10F)$. Every longer gap is
therefore absent on this event. Its complementary
expected length is $O_b(nJ^{-1})$. Combining the small
and large estimates gives $C(L^{-\delta_0}+N^{-c})$
in normalized units for some $c>0$. For $L\le C_1n$
reduce the exponent to absorb the second term.
For $L>C_1n$ use the exponential maximum-length tail,
with $C_1$ sufficiently large. This proves
\eqref{eq:gap-tail}. Adjusting constants covers bounded
sizes and lengths.

\subsection{Regularity and uniqueness}
Take fixed bounded local tests $g,\Phi=(f_1,\ldots,f_d)$
of common step radius at most $w$, and write $G(t)$ for
the finite exact log partition function with potential
$g+t\cdot\Phi$. Group $k\ge 2w+1$ consecutive portions
of the product, with a possibly shorter final group.
Its maximal length $B_i$ is the sum of the maxima of
its portions. Local scores decompose into group functions
and interactions across adjacent group seams. Once the
choices are fixed, entry and exit sites of each group
are fixed by the cut vertices. The seam terms involve at
most $2w$ centers per seam, and the step window can see
at most one seam. Thus the adjacent weight factors lie
in $[e^{-J_0},e^{J_0}]$ for a constant uniform on a compact
parameter ball. There is no uniform bound needed on the
alphabets. Summing future choices in the product, the
conditional transitions from a group value to the next
value dominate a common probability times $e^{-2J_0}$.
The common measure is obtained by normalizing the same next-site
and future weights before multiplying by the pair factor. This gives geometric
contraction in total variation by iterating the minorization.
Consequently, for group-centered random terms $Y_i$ bounded
by $c_i$ and depending on a group and its two neighbors,
\[
 \operatorname{Var}\Big(\sum_iY_i\Big)\le C\sum_i c_i^2.
\]
Overlapping intervals use the bound $4c_ic_j$.
At distance at least three, condition on the last value of
the left interval and use contraction up to the first
value of the right one. Sum the resulting geometric
covariance bounds by $2c_ic_j\le c_i^2+c_j^2$.

For a unit $e$ retain in $e\cdot S_\Phi$ only terms centered
in groups with $B_i\le L$. Groups longer than $L$ contribute
at most $C D_L$, where $D_L=\sum_{B_i>L}B_i$. By the
largest portion in each group,
$D_L\le k\sum_{\ell_i>L/k}\ell_i$. Bound the variance of
the truncated score under each intermediate tilted law by
$C\sum_{B_i\le L} B_i^2$ using the preceding estimate.
The same seam bounds apply to a tilt by the truncated
score. The second derivative of the finite log sum along
that tilt is this variance. Adding back the other centers
costs at most $C|u|D_L$ in each log sum. Thus
\begin{equation}\label{eq:second}
 0\le G(t+ue)+G(t-ue)-2G(t)
 \le C u^2\sum_{B_i\le L}B_i^2+C|u|D_L .
\end{equation}
By \eqref{eq:gap-tail} the normalized expected tail is
$O(L^{-\delta})$, and dyadic summation gives
$O(L^{1-\delta})$ for the normalized expected truncated
square sum, reducing to $0<\delta<1$. Uniform integrability
from the length moments passes the log sums to their
pressure limits along deterministic endpoint sequences.
With $L\asymp |u|^{-1}$, \eqref{eq:second} bounds
the limiting second difference by $C|u|^{1+\delta}$.

For a finite convex function this forces a unique supporting
slope at each point by testing opposite increments.
The remainders above the supporting plane are nonnegative
and each is bounded by this same second difference.
For points $x,y$ at distance $d$, take $z=y+de$ with
$e$ the direction of $\nabla p(y)-\nabla p(x)$ if this
difference is nonzero. Support at $x,y$ bounds
$d|\nabla p(y)-\nabla p(x)|$ by the remainder at $x$ evaluated
at $z$. This proves the local $C^{1,\delta}$ estimate.

For strong convexity let $W$ be the span of the differences
of the joint means of $\Phi$ in $\K_v$. On its unit sphere
the minimum width of these means is $b_*>0$ if $W\ne0$.
Hausdorff convergence of the exact sets and the length
bound give, with probability tending to one, score
oscillation at least $b_*n/2$ for all these directions
and maximum length at most $C n$. Choose $k$ large but
fixed so the total cost in oscillation from padding all
groups separately is small compared to $b_*n$. There
are at most $Cn/k+1$ groups. For group $i$ let $R_i$
be its separate oscillation in the direction $e$.
With neighbors fixed its conditional oscillation including
both seams is at least $r_i=(R_i-C_2 w)_+$ with a
constant depending on the test norms. The sum of these
$r_i$ is at least $c n$ by the product and the choice
of $k$. Also $r_i\le C B_i$. By \eqref{eq:gap-tail}
choose a fixed $L$ so the sum on short groups is at least
$cn/2$ with probability bounded below simultaneously for all
$e$. Indeed $CD_L$ bounds the discarded oscillation in every
unit direction, and Markov's inequality controls $D_L$ on
the width and length event.

Select the parity of groups carrying the larger short
sum before sampling the path. Conditional on the other
parity the choices factor. Each short group has at most
$\sum_{l\le L}4^l$ choices, and its group and seam log weight
ratios are bounded on the compact parameter ball. Every
short choice therefore has conditional probability at least
$a_L>0$. Two extreme choices bound its conditional
variance below by $a_L^2 r_i^2$. Conditional variances
add on the free parity. Cauchy--Schwarz and the group
count give a lower bound $c_L n$ on their sum. Integrate
the total variance inequality and the positive-probability
environment event. Differentiating the expected log sum
at finite distance is justified by the length moments.
Its normalized Hessian is bounded below on $W$ by a
positive constant on compact parameter balls, eventually
along the endpoint sequence. Integrate the bound along a segment
in the ball with endpoints $t,t'$ and $t'-t\in W$. In the chord
inequality, a normalized Hessian lower bound $c_L$ gives the
correction $\tfrac12c_L\theta(1-\theta)|t'-t|^2$ at interpolation
fraction $\theta$. Pass to the pressure limit. For $a\perp W$ the pressure increments
are the affine term $a\cdot\lambda(\Phi)$, constant as a
function of $\lambda\in\K_v$. This proves the claimed
strong convexity on $W$ also when the affine hull is
proper.

At a local potential $g$, every maximizing record in
\eqref{eq:pressure} supplies the supporting slope for
each scalar test perturbation. Differentiability for the
countable determining cylinders, including $1$, gives a
unique record $\lambda_{v,g}$. The quenched rate has a unique zero,
giving exponential
concentration outside any fixed neighborhood. The normalized
Shannon entropy of the finite quenched path law tends to
$h(\lambda_{v,g})$, by subtracting its normalized expected
score from the log partition function. The common pressure and rate
also give selection for the sublinear-slack laws. Along convergent
directions and finite tilt parameters, a limit of
maximizers is an optimizer at the limiting parameters because
upper semicontinuity gives the upper comparison, and
continuity of pressure in direction follows by applying
its simultaneous endpoint limit to a diagonal sequence
of deterministic endpoints. Such a diagonal can be
chosen on the probability-one event, and uses continuity
at each parameter in the uniform bound on masses.
Uniqueness then gives continuity of the selected record
and of its entropy by subtraction in \eqref{eq:pressure}.

For each mean in the relative interior of the projection
of $\K_v$ onto $\Phi$, the pressure minus its pairing
with the desired mean is coercive on $W$. A relative
ball of means gives the linear lower bound for large
tilts, since $h+\lambda(g)$ is uniformly bounded.
A minimizer has the desired gradient and is unique on
$W$ by strong convexity. The corresponding record is the
unique maximizer of $h+\lambda(g)$ at those means.
The same convexity along a supporting direction excludes
a relative boundary gradient at a finite tilt. These
conclusions complete part~3 of Theorem~\ref{thm:main}.

\section{Rays and their sets of limits}\label{sec:rays}
Use the metric $e^{-m}$ for longest common initial word
of $m$ steps, and zero for identical words. A cylinder
specifies a finite prefix from a fixed initial site.
Write $D=h/a$ as in the main theorem.

\begin{theorem}\label{thm:rays}
On the common probability-one event of Theorem~\ref{thm:main}
and the shape and length estimates below, every infinite
simple geodesic has a direction. Each direction has a ray
from each site. For a nonempty compact connected
$C\subset\K_v$, in any cylinder containing a ray of direction
$v$, the rays in that direction whose prefix record cluster
set is exactly $C$ form a nonempty set of dimensions
\[
                  \dim_H=\inf_C D,qquad \dim_P=\max_C D.
\]
All dimensions refer to the step metric. The statement also
holds in the graph of any prescribed countable list of
local Borel coordinates.
\end{theorem}

For geometry, write $z_i$ for the displacement at step $i$
from a fixed site. By (2.1) and a union over coordinate
competitors using (2.2), eventually $c i\le |z_i|\le i$
for every such geodesic prefix. On dyadic $R$, use (1.2)
and a polynomial union over pairs in a radius-$3R$ ball
to bound all shape errors by $O(R^{3/4})$ eventually.
For $R\le i\le j\le 2R$ on the same geodesic this implies
\[
 \mu(z_i)+\mu(z_j-z_i)-\mu(z_j)\le C R^{3/4}.
\]
Subtract the supporting functional of $\mu$ at $z_j$.
For unit $u,v$ the deficit
$\mu(u)-\nabla\mu(v)\cdot u\ge c'|u-v|^2$ follows locally
from (23.16), with charts agreeing at their ends, and
away from the diagonal by strict convexity and compactness.
Discard the nonnegative deficit of the second summand.
Thus the angular oscillation in each dyadic step range is
$O(R^{-1/8})$. Summing the geometric series gives existence
of direction and
\begin{equation}\label{eq:raydir}
 |z_i-|z_i|v|\le C i^{7/8},
\end{equation}
also for finite paths with $v$ replaced by their terminal
direction by truncating the dyadic sum. These estimates
can be intersected over all starting sites. Local compactness
of words gives a subsequential prefix limit of exact paths
to rounded $jv$. Its prefixes are simple and exact and
\eqref{eq:raydir} gives its direction. Every ray's prefix
limits are in $\K_v$. Consecutive record measures have
vanishing jumps in the weak metric, by bounded changes in
displacement and finitely many padding changes per test.
A compact cluster set of a sequence with vanishing jumps is
connected, since a partition into two separated compact
parts would force infinitely many visits away from both.
The same holds with prescribed local Borel coordinates,
and using the full infinite future near prefix ends gives
the same limits.

For the upper dimensions we give the count at step depth.
For each nonempty compact $F\subset\K_v$ and $\epsilon>0$,
some fixed tolerance $\delta>0$ gives for all sufficiently
large $m$ at most $\exp(m(\max_F D+\epsilon))$ exact
words of length $m$ with direction within $\delta$ of
$v$ and record within $\delta$ of $F$. Otherwise take
violations at increasing depths with $\delta\downarrow0$.
Pigeonhole the endpoint at loss $O(\log m)$ in log
count. Pass to a subsequence with $m/n\to a$. The closed
upper bounds in Section~\ref{sec:entropy}, at each fixed
neighborhood of $F$ and with mass within a fixed tolerance
of $a$, then with both tolerances going to zero, give
step rate at most
\[
           a^{-1}\max_{\lambda\in F:\ a(\lambda)=a}h(\lambda).
\]
The fiber is nonempty by compactness. This contradicts
the violations and keeps the mass correction in the
upper count. For Hausdorff dimension take $F=\{\lambda\}$
at each $\lambda\in C$. Every ray in question has
infinitely many qualifying prefixes. The sum of the
cylinder costs over all depths $m\ge M$ tends to zero
when the exponent exceeds $D(\lambda)+\epsilon$.
Take the infimum over $C$. For packing take $F=C$
and cover by the countably many sets of rays qualifying
at all depths after a fixed depth. Within each piece
a packing at small radii can be grouped by exponential
size classes. Only the counted prefixes in that size
class are used, with a shift of one in depth for open
balls. The sum of packing costs tends to zero for
exponent above $\max_C D+\epsilon$. Countable
subadditivity gives the upper packing dimension.

For the lower bounds take a reference $v$-ray in the
cylinder. Starting beyond the specified prefix, take
radial levels with $R_{i+1}=R_i+\lfloor R_i^{15/16}\rfloor$.
At first reaching radius $R_i$, keep the first strictly
positive outgoing edge thereafter, say $(a_i,b_i)$.
By \eqref{eq:loglength} in dyadic boxes the wait is
$O(\log R_i)$ uniformly over ray choices. The retained
edges are ordered and distinct. By \eqref{eq:raydir},
both their ends are $R_i v+O(R_i^{7/8})$ in displacement
from the initial site. Write $n_i=|a_{i+1}-b_i|$.
Then
\begin{gather*}
 n_i\sim R_{i+1}-R_i,\qquad
 (a_{i+1}-b_i)/n_i\longrightarrow v,\qquad |b_i|\le n_i^2
 \quad\text{eventually},\\
 \sum_{i<k} n_i=R_k+o(R_k),\qquad n_k+k=o(R_k).
\end{gather*}
The sum estimate follows by weighting the relative
errors by the radial increments. Keep the prefix through
the first retained edge and all the retained edges.
In each gap $b_i\to a_{i+1}$ insert any exact optimizer.
Each completed finite prefix has the optimal time of
the reference prefix. A repeated vertex on it would
enclose a closed interval of zero cost. This cannot
cross a positive separator and cannot be inside a simple
piece. Hence all products are simple, and partial prefixes
are optimal by substitution into a later completed
prefix. The gap wander is $O(n_i)=o(R_i)$ by the
translated length bounds, so the direction is preserved.

Choose $\lambda_*$ maximizing $D$ on $C$ by upper
semicontinuity. For each $j$ tour a finite $1/j$-net
of $C$ by finite $1/j$-chains and return to $\lambda_*$.
Such chains exist because the chain classes are relatively
open and have relatively open complements in $C$.
Concatenating tours gives targets $\lambda_j$ with
vanishing successive distances, cluster set $C$ and
infinitely many visits to $\lambda_*$. Take tolerances
$\epsilon_j\downarrow0$. By the simultaneous translated
exact lower count, for each $j$ all sufficiently late
gaps have a menu of exact words in the neighborhood of
$\lambda_j$ of tolerance $\epsilon_j$, including mass
tolerance. Keep a largest class of one step length
$m_i$, losing at most $\log(Cn_i+1)$ in log count.
Starting with a smaller entropy error gives a nonempty
menu $\mathcal B_i$ with
\[
 \log|\mathcal B_i|\ge n_i(h(\lambda_j)-\epsilon_j),
 \qquad |m_i/n_i-a(\lambda_j)|<\epsilon_j.
\]
There is a late threshold for every fixed target and
tolerance, on the already simultaneous event. Assign
consecutive gaps to successive stages $[k_j,k_{j+1})$ by
starting past the first threshold and extending stage
$j$ until the next threshold holds and
$R_{k_{j+1}}\ge(j+1)R_{k_j}$. All choices are then valid
on the whole stage.

At $b_k$ the full record measure is within a vanishing
weak error of the weighted average of the stage targets,
with weights $n_i$ for $i<k$. This follows for each
fixed test by the bounds on $\sum n_i$, the stage
tolerances, and the $O(k)$ seam and separator terms,
and then in a metric formed by a summable weighted list
of tests. Prefixes inside the next gap change this limit
estimate by $o(1)$ because the gap length is $o(R_k)$.
At stage ends the last stage dominates. Within a stage
the average interpolates between the previous ending
average and the current target, which approach each
other by the chain property. It follows that every ray
in the tree has cluster set exactly $C$, including when
$C$ is nonconvex.

Put the independent uniform probabilities on the menus.
The tree image is compact by continuity of the prefix
map. There is a common depth $M_k$ at $b_k$, because all
menus there have common lengths. With $j(i)$ the stage
of gap $i$, and $I_k=\sum_{i<k}\log|\mathcal B_i|$
over replaced gaps, we have
\[
 M_k=\sum_{i<k} n_i a(\lambda_{j(i)})+o(R_k),\qquad
 M_k\asymp R_k,\qquad M_{k+1}-M_k=o(M_k).
\]
Each cylinder meeting the tree at depth $M_k$ has
probability $e^{-I_k}$, and deeper cylinders have no
larger mass. Since $I_k\ge M_k\inf_C D-o(M_k)$,
the mass bound at all depths gives the Hausdorff lower
bound by the mass distribution principle. For packing,
at ends of stages targeting $\lambda_*$,
$I_k\ge M_k\max_C D-o(M_k)$. In any countable cover
of the tree, one piece meets it in positive outer
probability $p$. That intersection meets at least
$p e^{I_k}$ cylinders at these depths. Center disjoint
balls of radius $e^{-M_k}$ at one point of the piece
in each such cylinder. Their packing costs diverge for
exponent below $\max_C D$, giving infinite packing
premeasure for that piece. Thus the packing lower bound
also holds for arbitrary countable covers. Nonemptiness
gives the lower bound when the claimed exponent is zero.
This proves Theorem~\ref{thm:rays}. Its dimension formulas
have the form of saturated-set results in dynamics,
for example \cite{PfisterSullivan}. Here the admissible
products use exact undirected geodesics and the entropy
is conditional on the field, in step units.

A continuous affine finite readout $p$ of $\K_v$ gives
the analogous formula for a prescribed nonempty compact
connected set $B\subset p(\K_v)$. Write
$d(y)=\max_{\lambda:\,p(\lambda)=y}D(\lambda)$ for the
readout map $p$, and $c=\inf_{y\in B}d(y)$.
The compact lift
$\{\lambda:p(\lambda)\in B, h(\lambda)\ge c a(\lambda)\}$
has connected (convex) fibers and projects onto $B$.
A separation of the lift into two compact
parts would induce a separation of $B$ since each fiber
is connected, so the lift is connected. Its infimum of $D$ is $c$ and its maximum
is $\max_{y\in B}d(y)$. The upper prefix counts use
the fiber over a single $y$ for Hausdorff and the
preimage of $B$ for packing. The lift and these counts give
$\inf_B d$ and $\max_B d$, respectively. This also applies
to finite adjoined Borel readouts. For the entire directional
ray family the upper count uses $F=\K_v$ and a maximizing
singleton target gives the reverse bounds.

\section{The invariant face and entropy levels}\label{sec:phases}
Under the assumptions of Theorem~\ref{thm:main}, the probability normalization of $\K_v$
is a compact face of the invariant record probabilities.
This uses a transfer of finite-scale tests to the rooted
field using only its finite marginal bounds. The invariant
laws here describe traversal-rooted fields. Their field
marginals need not be the original iid field law.

For each fixed weak tolerance, the iid failure probability
for the following joint property is $O_A(k^{-A})$ for
every $A$. Simple exact $k$-step paths from the root
have endpoint displacement at least $c k$, and their
records are within the tolerance of the body in their
actual direction. The speed bound follows from (2.1)--(2.2).
The outer record bound at fixed tolerance follows from the
fixed strip sizes and finite subcover in Section~\ref{sec:sets},
with summable shape errors faster than any power. To
make the test local, take the error on a finite determining
list of cylinders and compute the minima in a large
deterministic box of radius $Ck$ with all necessary field
windows. Under the iid law every plane minimizer to
distance at most $k$ is inside that box except on an
exponential error, by (2.1)--(2.2). Hence the test for all
restricted simple $k$-step minimizers has the same iid
failure estimate. Rooted field marginals under every
$\bar\lambda$ charge the failure by at most
$C(k+1)^2\sqrt{O_A(k^{-A})}$ by Section~\ref{sec:sets}.
Thus outside a $\bar\lambda$-null set the properties hold
eventually at every prescribed tolerance along orbit
blocks. All those blocks on the actual word minimize also
in the box by two-sided optimality.

Let $\bar\lambda$ have ergodic decomposition with components
$\eta$, and write $w_\eta=\eta(d_0)$. Apply Birkhoff to
the step vector and a countable determining list. The
transferred tests imply $|w_\eta|\ge c$ and
$\eta/|w_\eta|\in\K_{w_\eta/|w_\eta|}$ for almost every
component. Separately padding the orbit blocks costs
vanishing error and step-to-distance normalization is
exact in the limit. The current-time integral in such a
component is $\mu(w_\eta)$ by shape, realization and
the time tail bound. Also $\lambda(d_0)=v$ by
telescoping the displacement. Thus for expectation over
the component measure,
\[
 \mu(v)/a(\lambda)=\mu(\EE w_\eta)
 \le \EE\mu(w_\eta)=\mu(v)/a(\lambda).
\]
The last equality uses the integrable current-time
observable under $\bar\lambda$. Subtract the supporting
functional at $v$. Strict curvature and the positive
speed imply positive alignment of almost every $w_\eta$
with $v$. This keeps the normalized components in the
same body. If a probability in the body is a positive convex mixture
of invariant probabilities, the ergodic components of
both summands belong to the probability body almost surely
by uniqueness of ergodic decomposition. The compact convex
body contains their barycenters, which proves the face property.
Its extreme points are
precisely its ergodic laws.

In displacement units the normalization map preserves
segments as sets, with different coefficients in general.
If $d\theta(\eta)$ is the ergodic decomposition of
$\bar\lambda$, the representing weights for
$\eta/|w_\eta|$ are $a(\lambda)|w_\eta|\,d\theta(\eta)$.
They integrate to one by the common direction and the
mean step formula. Reversing the change gives uniqueness.
Thus the displacement body is also a metrizable Choquet
simplex with the corresponding extreme points.
By affinity of $h$, the unique tilted laws are extreme.

For density, take the projections $P_j$ onto the first
$j$ determining cylinder integrals. The function
$H_j(z)=\max_{P_j\lambda=z}h(\lambda)$ is concave and
upper semicontinuous, and continuous on the relative
interior. Every relative interior point has a supergradient
there that supports the entire function. A constrained
maximizer is consequently an equilibrium of a local
linear tilt, hence is unique. For a target $\lambda$ move
$P_j\lambda$ a proportion $1/j$ towards an interior point
of the projection, and take this tilted maximizer.
All subsequential limits agree with $\lambda$ by the
determining projections. The entropy of the maximizers
has lower limit at least $h(\lambda)$ by concavity and
nonnegativity, and upper limit at most $h(\lambda)$ by
upper semicontinuity. For entropy approximation by unique
equilibria in dynamical systems, see
Comman~\cite[Theorem 1]{Comman}.

There is exactly one finite geodesic at all endpoint pairs
when the weights are atomless, by conditioning on a
differing edge. Its limiting body is a singleton and its
entropy is zero by the count. With any atom the maximal
entropy is positive. Indeed use Jacquet's positive-probability
unit square with that atom on all edges and opposite
endpoints. On a shortest-in-steps exact optimizer there
are linearly many disjoint taken copies of this pattern
off an exponentially small error. The two-step flips
in them have identical length and time. A repetition
would erase to a shorter exact optimizer, contrary to
the choice of base path, so all flips give distinct exact
paths. The total count formula gives positive maximum.
The next argument gives zero-entropy records, so the
simplex is nontrivial. The uniqueness theorem for a
nontrivial metrizable simplex with dense extremes
\cite[Theorem 2.3]{Poulsen} identifies it with the Poulsen
simplex. The same conclusion holds with the field consisting
only of weights, since all the preceding constructions
and the flip count work for this observation space.

To prove zero-entropy density, fix a target and a
neighborhood defined by a finite list $\Psi$.
Take exact realizing paths and the preserved classes of
Section~\ref{sec:entropy} with large fixed $L$. On each
path choose an offset minimizing total boundary zero-run
length across full blocks. Averaging over offsets and
passing the local Borel run-length test to the realizing
law bounds this total by $Cn/L+o(n)$, with $C$ independent
of $L$. Replace every full word by the lexicographically
first word in its preserved class. Simplicity and the
neighborhood constraints hold as before. The total
boundary-letter charge on aligned blocks is unchanged.

For fixed $t$ a $t$-word window on the new path can be
coded given its rooted field by a phase (the offset
modulo $L$), raw incomplete fragments and, for each
complete aligned block, its displacement, score bins,
zero-run lengths and letters. These data decode the
first preserved word, and decoding its displacement
locates the next field. Fixed-size bin and length
descriptions and self-delimited letter runs give a prefix
code at fixed $L,t$, with a flag for the raw word.
Allow all phases and take the shortest valid such
description including the raw option. Its length is a
bounded local Borel test at fixed $L,t$. In the sum
over all $t$-word starts a block is charged at most $t$
times and the initial and terminal fragments at most
$O(L+\log L)$ per window in code length. Consequently
the normalized total code length is at most
$C_\Psi(L+\log L)+C_\Psi t\log(L+1)/L+o(1)$
at fixed $L,t$ along the replaced paths. Take a record
limit of these paths using the specified countable code
tests. Under this limit the conditional entropy of a
$t$-word is bounded by the expected prefix code length
times $\log 2$ for bit codes. Divide by $t$ and let
$t\to\infty$. Its $h$ is at most $C_\Psi\log(L+1)/L$.
Choosing $L$ large keeps the limit in the neighborhood
and makes this bound arbitrarily small. Thus by upper
semicontinuity and Baire, the zero-entropy records form
a dense $G_\delta$. Extreme points of a compact
metrizable convex body form a $G_\delta$ since the
nonextremes are a countable union of compact sets of
midpoints of pairs with prescribed positive separation.
Combining with density of unique tilts gives dense
ergodic zero-entropy records.

For every $(\lambda,c)$ with $0\le c\le h(\lambda)$
mix $\lambda$ with nearby zero-entropy records to get
nearby laws of height $c$, using affinity. The
finite-projection approximation then gives convergence
by unique local tilts jointly in law and entropy.
Upper semicontinuity gives the reverse inclusion, so the
closure of the unique-tilt entropy graph is the entire
hypograph subject to $c\ge0$. For $0<c<h(\lambda)$,
height $c$ itself is attained by unique local tilts
in every neighborhood of $\lambda$. To see this take a
convex cylinder neighborhood, a nearby low point therein,
and a smaller cylinder neighborhood of the low point
where $h<c$. Refine both cylinders by a common finite
projection. There are relatively interior means in the
low cylinder and near the target projection with
$H_j>c$ by mixing toward a relative interior mean.
Continuity of $H_j$ along their segment gives an interior
mean with value $c$ in the original neighborhood.
The supergradient construction supplies its unique
tilted law.

In the atomic case every finite bounded local tilt has
positive entropy. Once the body is nontrivial some finite
test direction has positive width. Use the group and
parity argument of Section~\ref{sec:selection} in this
direction at the given base tilt. On the positive
probability event a linear number of bounded-size groups
of the free parity have nonzero corrected oscillation,
since their sum is linear and each is bounded.
Their conditional alphabets have at least two choices
each with probability at least $a_L$. Conditional
entropy and the chain rule give expected finite Gibbs
path entropy at least $c n$. For deterministic endpoint
sequences, Gibbs empirical mixtures converge to the
selected law by the deviation bound. Equation
\eqref{eq:entropy-upper} bounds the limiting normalized
entropy above by $h$ of that law, also in expectation
by the length moments. This proves positivity.

These results give a directional ray family of positive
dimensions exactly for atomic laws. A segment from a
zero-entropy law to a maximizing law for $D$ realizes
all intermediate step entropies by continuity of the
ratio of affine functions on the segment. For each direction,
subsegments give every pair $(s,t)$ with
$0\le s\le t\le\max_{\K_v}D$ as the Hausdorff and packing
dimensions in a cylinder admitting that direction, by
Theorem~\ref{thm:rays}. The infimum
for a general compact connected set need not be
attained. If $D(\lambda_*)>0$ and zero-entropy
$\eta_j\to\lambda_*$, join consecutive points
$(1-1/j)\eta_j+\lambda_*/j$ for $j\ge2$ by segments and
add the limiting point. This set is compact and
connected with positive $D$ everywhere and infimum zero.

\Needspace{12\baselineskip}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}